\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,shapes.geometric}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{pairink}{HTML}{006BA4}
\definecolor{pairfill}{HTML}{DCEBF5}
\definecolor{disink}{HTML}{C85200}
\definecolor{disfill}{HTML}{FDECE0}
\definecolor{coldink}{HTML}{1F5AA6}
\definecolor{coldfill}{HTML}{DCEAF7}
\definecolor{hotink}{HTML}{9E2424}
\definecolor{hotfill}{HTML}{F8E4E2}
\definecolor{accentred}{HTML}{C02828}
\definecolor{midgray}{HTML}{6E757C}

\newcommand{\papertitle}{Pair Superfluidity against Static Repulsion\\[0.14em]
  in a Difference-Density Ohmic Bath}
\newcommand{\pdfpapertitle}{Pair Superfluidity against Static Repulsion in a Difference-Density Ohmic Bath}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 27, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Rigorous pair binding, superfluid drag, and pair superfluidity against static bath-relaxed repulsion in two-component lattice bosons coupled to a difference-density Ohmic bath},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.32\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}
\AddToHook{cmd/subsection/before}{\par\Needspace{7\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{opsthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{opsrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{opsthm}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{opsrem}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.44\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.05}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.34\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}

\newcommand{\Prob}{\mathbb P}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\Uad}{U_{\mathrm{ad}}}
\newcommand{\Ubare}{U_{\mathrm{bare}}}
\newcommand{\ad}{\mathrm{ad}}
\newcommand{\bare}{\mathrm{bare}}
\newcommand{\diff}{\mathrm{diff}}
\newcommand{\com}{\mathrm{com}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{12.2pt}{16.2pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
Repulsive static interactions and Ohmic dissipation are each conventionally expected to suppress bosonic superfluidity. Here we prove that for two identical bosonic species with only single-particle hopping (no bare pair hopping), local coupling to independent Ohmic baths through the \emph{difference density} \(n_{x\uparrow} - n_{x\downarrow}\) can sustain pair binding and pair superfluidity despite both effects, even when the bath-relaxed interaction \(\Uad > 0\) is strictly repulsive. The Caldeira--Leggett counterterm (with reorganization energy \(c\)) separates \(\Uad\) from the instantaneous bare coefficient \(\Ubare = \Uad - 2c\): while \(\Ubare \ge 0\) precludes binding for unfrustrated hopping, inside the retarded window \(\Ubare < 0 < \Uad\) single-particle hops break local neutrality and are damped by fast bath modes, whereas neutral two-step pair co-tunneling avoids net bath displacement and gives pairs a second-order kinetic advantage over separated particles. At zero temperature in the continuum Ohmic bath without an infrared cutoff, strong dissipation at fixed \(u = \Uad/A\) (with pair-hopping scale \(A = t^2/[(2p - 1)\omega_c]\) for hopping \(t\), cutoff \(\omega_c\), and damping \(p > 1\)) yields the exact small-hopping limit \(\Delta/A \to \max(2z - u, 0)\) for the two-particle binding energy \(\Delta\) on finite \(z\)-regular graphs with at least two vertices (along with non-asymptotic finite-hopping bounds), while for balanced canonical hard-core near-ground states on even square tori the fraction of particles paired on site approaches unity for \(0 \le u < \sqrt{10} - 3\) and, at up to half filling per species, vanishes for \(u > 8\). At positive temperature on arbitrary finite graphs, difference-density baths yield positive-semidefinite matrices of winding-sector weights at \(\Uad \le 0\) and, wherever nonzero winding is accessible with nonzero bath coupling at every site, sustain positive Andreev--Bashkin superfluid drag into weak repulsion at fixed volume, whereas under the same conditions sum-density baths give negative drag at particle--hole-symmetric hard-core half filling, even on non-bipartite lattices. Finally, in two and three dimensions, a single fixed grand canonical Hamiltonian exhibits both a high-temperature disordered phase and a low-temperature pair superfluid with three-dimensional pair off-diagonal long-range order, two-dimensional algebraic pair order, exponential single-particle decay, positive common-mode superfluid stiffness, and vanishing counterflow stiffness. All twenty-eight main theorems are formalized with proofs in Lean~4.36.0.
\end{abstract}

\Needspace{10\baselineskip}
\tableofcontents

\section{Introduction}\label{sec:intro}

Multi-component bosonic superfluids support composite ordered phases in which individual particles fail to condense while bound pairs or particle--hole dipoles sustain dissipationless flow, with off-diagonal superfluid-density response governed by the Andreev--Bashkin entrainment effect~\cite{andreev1975,fil2005}. In lattice models of two identical bosonic species, two canonical regimes are well known: strong interspecies repulsion at commensurate total filling can stabilize a counterflow superfluid with negative drag, whereas net attractive static interactions can stabilize a paired superfluid with positive drag~\cite{kuklov2003,kuklov2004,kuklov2004psf,sellin2018}. A far more subtle question arises when static interactions remain strictly repulsive after integrating out an environment: can a dissipative bosonic bath, coupled solely to on-site occupation numbers with zero bare pair hopping, dynamically bind pairs and stabilize macroscopic pair superfluidity against a strictly positive bath-relaxed repulsion \(\Uad > 0\)?

In this paper we answer that question in the affirmative with rigorous theorems across finite-graph transport, zero-temperature few-body and many-body pairing, and positive-temperature macroscopic pair order in two and three dimensions. The microscopic mechanism relies on coupling each site \(x\) to an independent Ohmic bath of harmonic oscillators~\cite{fv1963,cl1983,leggett1987} through the \emph{difference density} \(s_x = n_{x\uparrow} - n_{x\downarrow}\). Writing \(\rho(\dd\omega) = J(\dd\omega)/(\pi\omega)\) for the reorganization measure of total mass \(c = \int \rho(\dd\omega)\), the local bath-plus-matter Hamiltonian with its standard Caldeira--Leggett compensating counterterm takes the form
\begin{equation}\label{eq:intro-local}
  H_{\mathrm{loc},x}
  = H_{B,x} + s_x X_x + c s_x^2 + \Uad n_{x\uparrow} n_{x\downarrow}
    + V_\uparrow(n_{x\uparrow}) + V_\downarrow(n_{x\downarrow}).
\end{equation}
Completing the square in the bath oscillators removes the linear shift and leaves \(\Uad n_{x\uparrow} n_{x\downarrow}\) as the exact static interspecies contact cost (beyond single-species terms) once the bath has relaxed. In particular, when \(\Uad > 0\), static double occupancy carries a positive interspecies contact cost. Expanding the compensating counterterm \(c s_x^2 = c(n_{x\uparrow}^2 + n_{x\downarrow}^2 - 2 n_{x\uparrow} n_{x\downarrow})\), however, reveals a different instantaneous cross-species contact coefficient on time scales faster than the bath cutoff \(\omega_c\):
\begin{equation}\label{eq:intro-ubare}
  \Ubare = \Uad - 2c = \Uad - 4\alpha_- \omega_c,
\end{equation}
for the exponential Ohmic law \(\rho(\dd\omega) = 2\alpha_- \ee^{-\omega/\omega_c} \mathbf{1}_{\omega > 0}\,\dd\omega\) with \(c = 2\alpha_- \omega_c\).

\subsection{The retarded pairing window}\label{subsec:intro-retarded}

The distinction between \(\Ubare\) and \(\Uad\) divides parameter space sharply along the line \(\Ubare = 0\) (\(\Uad = 2c\)). As we prove rigorously at both positive temperature (Theorem~\ref{thm:thermal-binding}) and zero temperature (Theorem~\ref{thm:reflection}), whenever \(\Ubare \ge 0\) (specifically, for real symmetric hopping \(-t J\) with \(t \ge 0\), nonnegative off-diagonal entries \(J_{ij}\), and almost-everywhere disjoint nonnegative sources with \(2\norm{r_i}_2^2 \le \Uad\) in the zero-temperature spectral setting, or for nonnegative hopping \(t(e) \ge 0\) and \(\Uad \ge 2\rho_j(\R)\) at every site in the positive-temperature thermal setting), positive binding is excluded according to these spectral and thermal criteria: the two-particle binding energy obeys \(\Delta(\Uad) \le 0\), and the canonical two-species bath-normalized thermal partition function satisfies \(Z_2(N, P; \Uad) \le Z_1(N) Z_1(P)\).

Within the \emph{retarded window}
\begin{equation}\label{eq:intro-window}
  \Ubare < 0 < \Uad
  \qquad \Longleftrightarrow \qquad
  0 < \Uad < 2c = 4\alpha_- \omega_c,
\end{equation}
we establish pair binding and pair order in three separately specified regimes. Physically, although static bath relaxation leaves a strictly repulsive interspecies contact cost \(\Uad > 0\), starting from an initially neutral pair and an empty neighboring site, a single-particle hop creates opposite difference charges (with signs determined by which species hops, e.g.\ \(s_x = -1\), \(s_y = +1\) for an \(\uparrow\) hop) whose rapid bath displacement strongly suppresses single-particle mobility, reminiscent of polaronic mass enhancement~\cite{holstein1959,bonca2000} and of the reduction of superfluid regions in Ohmically damped Bose--Hubbard models~\cite{dalidovich2009} (independent local Ohmic reservoirs coupled to lattice occupations have also been studied beyond mean field in one-dimensional hard-core boson systems~\cite{cai2014}). By contrast, virtual two-step excursions that restore \(s_x = s_y = 0\) within a short time \(\tau \sim \omega_c^{-1}\) avoid permanent bath displacement: same-particle return excursions to a neighbor and back give the diagonal contribution \(-2zA\), while the two time orderings of pair translation across a bond give the off-diagonal effective pair hopping \(-2A\), yielding a delocalized pair kinetic energy of \(-4zA\) (versus \(-2zA\) for separated particles) on a \(z\)-regular graph, where \(A = t^2/[(2p-1)\omega_c]\) with \(p = 2\alpha_- > 1\). The resulting leading-order binding gain \(2zA - \Uad\) is strictly positive throughout \(0 < u = \Uad / A < 2z\) at sufficiently small \(t/\omega_c > 0\), even though bare pair hopping is identically zero.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.10,0.95) rectangle (8.60,5.95);

  \fill[pairfill] (1.10,0.95) rectangle (1.222,5.95);

  \fill[disfill] (7.10,0.95) rectangle (8.60,5.95);

  \draw[pairink,densely dashed,line width=0.8pt] (1.222,0.95) -- (1.222,5.95);
  \draw[midgray,densely dotted,line width=0.7pt] (4.10,0.95) -- (4.10,5.95);
  \draw[disink,densely dashed,line width=0.9pt] (7.10,0.95) -- (7.10,5.95);

  \draw[pairink,line width=1.45pt] (1.10,5.298) -- (7.10,0.95) -- (8.60,0.95);
  \fill[pairink] (1.10,5.298) circle (1.8pt);
  \fill[pairink] (4.10,3.124) circle (1.8pt);
  \fill[pairink] (7.10,0.95) circle (1.8pt);

  \draw[disink,dash dot,line width=1.25pt]
    plot[smooth] coordinates {
      (1.100,3.124) (1.475,2.979) (1.850,2.813) (2.225,2.622)
      (2.600,2.399) (2.975,2.136) (3.350,1.820) (3.725,1.433) (4.100,0.950)
    };
  \draw[disink,fill=white,line width=0.85pt] (1.100,3.124) circle (1.8pt);
  \draw[disink,fill=white,line width=0.85pt] (2.600,2.399) circle (1.8pt);
  \draw[disink,fill=white,line width=0.85pt] (4.100,0.950) circle (1.8pt);

  \draw[pairink,line width=2.2pt] (1.10,5.298) -- (1.222,5.298);
  \draw[pairink,fill=white,line width=0.8pt] (1.222,5.298) circle (1.6pt);
  \draw[disink,line width=2.0pt] (7.10,0.97) -- (8.60,0.97);

  \node[draw=accentred,fill=accentred,regular polygon,regular polygon sides=4,inner sep=1.5pt]
    at (4.10,2.051) {};
  \node[draw=accentred,fill=white,line width=0.85pt,regular polygon,regular polygon sides=4,inner sep=1.5pt]
    at (2.60,1.769) {};

  \draw[pairink,->,line width=0.65pt] (1.92,5.38) -- (1.26,5.38);
  \node[anchor=west,font=\fontsize{6.2pt}{7.2pt}\selectfont,text=pairink,align=left] at (1.96,5.35)
    {\(u < \sqrt{10}{-}3\):\\[-1pt]\(\langle D\rangle/k \to 1\)};

  \node[anchor=north,font=\fontsize{5.9pt}{6.9pt}\selectfont\bfseries,text=disink,align=center] at (7.83,4.28)
    {Zero\\[-1.5pt]contact\\[-0.5pt]\(u > 8\)\\[-1pt]\(k \le L^2/2\)\\[-1pt]\(\langle D\rangle/k \to 0\)};

  \draw[accentred,->,line width=0.6pt] (4.85,1.52) -- (4.22,1.96);
  \node[anchor=west,font=\fontsize{6.2pt}{7.2pt}\selectfont,text=accentred,align=left] at (4.88,1.50)
    {Cert.~I\\[-1pt]\((2,\,10^{-5})\)};

  \draw[accentred,->,line width=0.6pt] (2.15,1.38) -- (2.50,1.68);
  \node[anchor=west,font=\fontsize{6.2pt}{7.2pt}\selectfont,text=accentred,align=left] at (1.28,1.25)
    {Cert.~II \((4,\,10^{-3})\)};

  \draw[pairink,line width=1.45pt] (3.65,4.98) -- (4.10,4.98);
  \fill[pairink] (3.875,4.98) circle (1.5pt);
  \node[anchor=west,font=\fontsize{6.3pt}{7.3pt}\selectfont] at (4.16,4.98) {\(\lim_{t\downarrow 0}\Delta/(8A)\)};

  \draw[disink,dash dot,line width=1.25pt] (3.65,4.52) -- (4.10,4.52);
  \draw[disink,fill=white,line width=0.8pt] (3.875,4.52) circle (1.5pt);
  \node[anchor=west,font=\fontsize{6.3pt}{7.3pt}\selectfont] at (4.16,4.52) {\(\tfrac{1}{4}\)-fill lb \((4{-}u)/(8{-}u)\)};

  \node[draw=accentred,fill=accentred,regular polygon,regular polygon sides=4,inner sep=1.25pt]
    at (3.875,4.06) {};
  \node[anchor=west,font=\fontsize{6.3pt}{7.3pt}\selectfont] at (4.16,4.06) {Finite-\(t\) certificates};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.26,5.88) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.10,0.95) rectangle (8.60,5.95);

\foreach \u in {0, 2, 4, 6, 8, 10} {
  \pgfmathsetmacro{\tx}{1.10 + 0.75*\u}
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.95) -- (\tx,5.82);
  \node[below=2pt,font=\scriptsize] at (\tx,0.95) {\(\u\)};
}
\foreach \u in {1, 3, 5, 7, 9} {
  \pgfmathsetmacro{\tx}{1.10 + 0.75*\u}
  \draw[black,line width=0.45pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.45pt] (\tx,5.95) -- (\tx,5.88);
}
\node[font=\footnotesize] at (4.85,0.22) {Scaled relaxed repulsion \(u = \Uad / A\) (square torus, \(z = 4\))};

\foreach \v/\lbl in {0/0, 0.25/0.25, 0.5/0.5, 0.75/0.75, 1.0/1} {
  \pgfmathsetmacro{\ty}{0.95 + 4.3478*\v}
  \draw[black,line width=0.6pt] (1.10,\ty) -- (1.23,\ty);
  \draw[black,line width=0.6pt] (8.60,\ty) -- (8.47,\ty);
  \node[left=2pt,font=\scriptsize] at (1.10,\ty) {\(\lbl\)};
}
\foreach \v in {0.125, 0.375, 0.625, 0.875} {
  \pgfmathsetmacro{\ty}{0.95 + 4.3478*\v}
  \draw[black,line width=0.45pt] (1.10,\ty) -- (1.17,\ty);
  \draw[black,line width=0.45pt] (8.60,\ty) -- (8.53,\ty);
}
\node[rotate=90,font=\footnotesize] at (0.14,3.45) {\(\Delta/(8A)\) and pair fraction \(\langle D\rangle/k\)};

\node[anchor=north west,font=\footnotesize\bfseries] at (8.88,5.96) {(b)};

\begin{scope}[shift={(9.52,3.62)}]
  \node[anchor=west,font=\fontsize{6.9pt}{7.9pt}\selectfont\bfseries,text=subgray] at (0.0,2.14)
    {Single hop: bath dephasing};
  \draw[subgray!65,line width=0.9pt] (0.55,1.18) -- (3.15,1.18);
  \draw[disink,densely dashed,fill=disfill,line width=0.75pt] (0.55,1.18) circle (0.28);
  \draw[disink,fill=white,line width=0.95pt] (0.55,1.18) circle (2.2pt);
  \node[font=\scriptsize,text=disink] at (0.55,0.68) {\(s_x = -1\)};
  \draw[pairink,->,line width=1.0pt] (0.88,1.46) .. controls (1.50,1.76) and (2.20,1.76) .. (2.82,1.46);
  \node[font=\scriptsize,text=pairink] at (1.85,1.86) {\(-t\) (\(\uparrow\) hop)};
  \draw[disink,densely dashed,fill=disfill,line width=0.75pt] (3.15,1.18) circle (0.28);
  \fill[pairink] (3.15,1.18) circle (2.2pt);
  \node[font=\scriptsize,text=disink] at (3.15,0.68) {\(s_y = +1\)};
  \node[anchor=west,font=\fontsize{6.3pt}{7.4pt}\selectfont,text=disink,align=left] at (0.02,0.16)
    {Counterterm increment \(2c = 2p\omega_c\)\\[-1pt](\(\Ubare < 0 < \Uad\))};
\end{scope}

\begin{scope}[shift={(9.52,0.62)}]
  \node[anchor=west,font=\fontsize{6.9pt}{7.9pt}\selectfont\bfseries,text=pairink] at (0.0,2.45)
    {Two-step pair co-tunneling};
  \draw[subgray!65,line width=0.9pt] (0.55,1.42) -- (3.15,1.42);
  \draw[black,fill=white,line width=0.65pt] (0.55,1.42) circle (0.28);
  \node[font=\scriptsize,text=subgray] at (0.55,0.92) {\(s_x = 0\)};
  \draw[pairink,fill=pairfill,line width=0.8pt] (3.15,1.42) circle (0.28);
  \fill[pairink] (3.05,1.42) circle (2.1pt);
  \draw[disink,fill=white,line width=0.9pt] (3.25,1.42) circle (2.1pt);
  \node[font=\scriptsize,text=pairink] at (3.15,0.92) {\(s_y = 0\)};
  \draw[pairink,->,line width=1.0pt] (0.88,1.70) .. controls (1.50,1.98) and (2.20,1.98) .. (2.82,1.70);
  \draw[disink,->,densely dashed,line width=1.0pt] (0.88,1.14) .. controls (1.50,0.86) and (2.20,0.86) .. (2.82,1.14);
  \node[font=\fontsize{6.4pt}{7.2pt}\selectfont,text=pairink] at (1.85,2.10) {\(\uparrow\) then \(\downarrow\)};
  \node[font=\fontsize{6.4pt}{7.2pt}\selectfont,text=disink] at (1.85,0.72) {\(\downarrow\) then \(\uparrow\)};
  \node[anchor=west,font=\fontsize{6.3pt}{7.4pt}\selectfont,text=subgray,align=left] at (0.02,0.18)
    {Effective pair hop \(-2A\);\\[-1pt]leading gain \(2zA - \Uad\) (\(u < 2z\))};
\end{scope}
\end{tikzpicture}
\caption{Zero-temperature continuum-bath pair binding and canonical hard-core pairing on the square torus (\(z = 4\)).
\textbf{(a)} Asymptotic two-particle binding ratio \(\lim_{t \downarrow 0} \Delta(uA)/(8A) = \max(1 - u/8, 0)\) at fixed \(p > 1, u \ge 0\) (solid blue line; Theorem~\ref{thm:two-particle}). All canonical contact bounds refer to sufficiently accurate near-ground states in the closed Friedrichs form domains at fixed \(p > 1\) as \(t \downarrow 0\) (with energy allowance \(d A \cdot 2k\) in balanced sectors and \(d A L^2\) at quarter filling; Theorem~\ref{thm:canonical-contact}): asymptotic lower bound \((4 - u)/(8 - u)\) at separate quarter filling (\(k = L^2/4\)) on \(0 \le u < 4\) (dash-dotted amber curve, extended by continuity to \(0\) at \(u = 4\)), unit pair-saturation band \(0 \le u < \sqrt{10} - 3\) for all balanced fillings \(1 \le k \le L^2\) on even tori \(L \ge 4\) (shaded pale blue, open right boundary marked by dashed vertical line and open circle), and vanishing on-site pair-fraction region \(u > 8\) for balanced sectors on even tori \(L \ge 4\) with \(1 \le k \le L^2/2\) where \(\langle D\rangle/k \to 0\) (shaded pale amber, open left boundary marked by dashed vertical line). Also shown are the two non-asymptotic finite-hopping rational certificates valid for all \(L \ge 3\) (Theorem~\ref{thm:finite-hopping}): Cert.~I at \((p, t/\omega_c, u) = (2, 10^{-5}, 4)\) (\(\Delta/A \ge 2.02598\), filled red square) and Cert.~II at \((4, 10^{-3}, 2)\) (\(\Delta/A \ge 1.50705\), open red square). Uncertified regions remain white.
\textbf{(b)} Microscopic retarded pairing mechanism: starting from an on-site pair at \(x\) and an empty neighbor \(y\), a single \(\uparrow\) hop leaves \((n_{x\uparrow}, n_{x\downarrow}) = (0, 1)\) and \((n_{y\uparrow}, n_{y\downarrow}) = (1, 0)\) (\(s_x = -1\), \(s_y = +1\)), incurring a counterterm increment \(2c = 2p\omega_c\) (net frozen-bath diagonal energy shift \(2c - \Uad\)); same-particle return excursions give the diagonal shift \(-2zA\), whereas two-step pair co-tunneling (both time orderings, filled blue circle \(\uparrow\) and open amber circle \(\downarrow\)) restores \(s_x = s_y = 0\) with effective pair hopping \(-2A\) and leading-order binding gain \(2zA - \Uad\) for \(u < 2z\).}
\label{fig:binding-diagram}
\end{figure}

\subsection{Overview of the main results}\label{subsec:intro-overview}

To avoid any conflation of ensembles, limits, or hypotheses, our analysis keeps three distinct microscopic frameworks explicitly separated while anchoring all of them to the same continuum oscillator bath:

\begin{enumerate}
  \item \emph{Continuum oscillator influence functionals (Section~\ref{sec:models}).}
    Starting from the differential equations in the harmonic-oscillator number basis for an arbitrary bounded measurable drive \(r : [0, 1] \to \R\) and \(a = \beta\omega > 0\), we construct the unique bounded-column evolution, prove weighted nuclear summability at every \(t \in (0, 1]\), evaluate its exact diagonal trace series, and integrate the free-bath-normalized logarithm over any finite positive-frequency reorganization measure \(\rho\) (Theorem~\ref{thm:oscillator}). This yields the exact retarded two-time worldline weight for both differential (\(s = n_\uparrow - n_\downarrow\)) and common (\(s = n_\uparrow + n_\downarrow\)) local baths without requiring a finite free-bath trace.

  \item \emph{Finite-graph winding positivity (Section~\ref{sec:winding}).}
    On any finite graph with local occupation cap \(M\), equal particle number \(N\) per species, real (possibly signed) hopping \(t\), integer cut increments \(a\), and finite reorganization measures \(\rho_j\), we prove a combinatorial reachability criterion independent of \(\beta > 0\) and diagonal potential \(U\) (Theorem~\ref{thm:reachability}), positive semidefiniteness of all finite principal winding submatrices for a differential bath at \(\Uad \le 0\) with exact positive-definiteness equivalence to reachability when every site has nonzero bath coupling (Theorem~\ref{thm:gram-diff}), and for symmetric real hopping, antisymmetric cut increments, and \(N \le M\abs{V}\), strict positivity of the twisted partition function \(Z(\theta, \varphi) > 0\) at all real angles for both baths and arbitrary real \(\Uad\) via dyadic imaginary-time reflection (Theorem~\ref{thm:all-twists}). In the differential regime \(\Uad \le 0\), the Andreev--Bashkin drag is nonnegative, strictly positive when every site has nonzero bath coupling and a nonzero winding is reachable, and persists into a finite-volume window \(\Uad > 0\) (Theorem~\ref{thm:drag}). For a common bath at species-wise hard-core half filling (\(M = 1\), \(\abs{V} = 2N\)) with \(\Uad \ge 0\), symmetric hopping, antisymmetric cut increments, and complementary potentials \(W(1 - n) = U(n) + c_0\) on the \(N\)-particle sector, particle--hole conjugation of one species maps the common-bath drag to the negative of the differential-bath drag at \(-\Uad\) (nonpositive, and strictly negative under the same sitewise bath-coupling and winding conditions) without assuming bipartiteness (Theorem~\ref{thm:counterwinding}). Thermal partition functions obey \(Z_1(N)^2 \le Z_2(N, N; 0)\) (strict when every site has nonzero bath coupling and the sector is moving) and reverse to \(Z_2(N, P; \Uad) \le Z_1(N) Z_1(P)\) when \(t \ge 0\) and \(\Uad \ge 2\rho_j(\R)\) at every site (Theorem~\ref{thm:thermal-binding}).

  \item \emph{Zero-temperature pair binding (Section~\ref{sec:binding}).}
    In the real symmetric bosonic Fock space without infrared cutoffs, finite real coherent packets form a dense core for the free form norm and generate self-adjoint real Friedrichs Hamiltonians whose spectral bottoms equal the coherent Rayleigh infima (Theorem~\ref{thm:fock-friedrichs}). For arbitrary real symmetric hopping \(J\) on a nonempty finite graph and a general reservoir, reflection positivity gives \(\Delta(0) \ge 0\) and unit-Lipschitz bounds \(-1 \le (\Delta(v) - \Delta(u))/(v - u) \le 0\) for \(0 \le u < v\), whereas nonnegative off-diagonal \(J\) and separate nonnegative sources with \(\Ubare \ge 0\) enforce \(\Delta(\Uad) \le 0\) (Theorem~\ref{thm:reflection}). For unit-cutoff Ohmic baths at fixed \(p = 2\alpha_- > 1\), \(z \ge 0\), and \(u \ge 0\) (with \(A = t^2/(2p - 1)\) and \(\Uad = uA\)), \(\Delta(uA)/A \to \max(2z - u, 0)\) uniformly over all finite simple \(z\)-regular graphs (\(\abs{V} \ge 2\)) as \(t \downarrow 0\), with closed-domain near-ground contact probability tending to \(1\) for \(u < 2z\) and to \(0\) for \(u > 2z\) (Theorem~\ref{thm:two-particle}), complemented by Laplace inverse-moment bounds, an explicit finite-hopping lower bound, and two rational square-torus certificates (Theorem~\ref{thm:finite-hopping}). For canonical species-wise hard-core bosons on square tori \(L \ge 3\), averaging translated box partitions proves a volume- and density-uniform per-particle energy comparison \(\abs{E - A\lambda(u)} \le \varepsilon A(N_\uparrow + N_\downarrow)\) (Theorem~\ref{thm:canonical-energy}), giving uniform pair-fraction bounds for sufficiently accurate near-ground states in the closed Friedrichs form domains as \(t \downarrow 0\): \(1 - 16(k-1)/[(L^2-1)(8-u)]\) for \(0 \le u < 8\), \((4 - u)/(8 - u)\) at separate \(1/4\) filling for \(0 \le u < 4\) on even tori \(L \ge 4\), unit pair saturation for \(0 \le u < \sqrt{10} - 3\) at all balanced fillings on even tori \(L \ge 4\), and vanishing on-site pair fraction for \(u > 8\) on even tori \(L \ge 4\) with \(1 \le k \le L^2/2\) (Theorem~\ref{thm:canonical-contact}).

  \item \emph{Grand canonical pair superfluidity (Section~\ref{sec:superfluid}).}
    There exists a reference single-well parameter set (with cap \(\nu_0 \ge 2\), positive relaxed repulsion \(U_* > 0\), and zero bare pair hopping) and common thresholds \(0 < T_0 < 1 < B\) such that, for every finite cap \(\nu \ge \nu_0\) and every strictly positive relaxed repulsion satisfying \(0 < \Uad \nu^2 \le U_* \nu_0^2\) (\(\Ubare < 0 < \Uad\)) in the resulting fixed-Hamiltonian family (each with unique integer well minimum \((\nu - 1, \nu - 1)\)), held fixed while varying inverse temperature \(\beta\) and torus side \(L \ge 4\) in dimensions \(d = 2\) and \(d = 3\): throughout \(\beta \in [1, B]\), three-dimensional pair correlations satisfy \(G_2(x, y) \ge 1/2\); two-dimensional pair correlations obey \(a(1 + R)^{-\eta} \le G_2(x, y) \le (1 + R)^{-r}\) (\(a > 499/1000\), \(0 < \eta < 1/2048\), \(r > 0\)) with diverging off-diagonal row sum and vanishing volume average; in both dimensions, single-particle correlations decay exponentially (\(G_{1,\sigma} \le 2^{-D_1}\)), exact finite-box common stiffness stays uniformly positive (\(\beta\Upsilon_+ \ge b_0 > 133/100\)), and counterflow stiffness vanishes (\(\Pr(W_- \ne 0) \le L^d 2^{-(L-1)}\), \(\beta\Upsilon_- \to 0\)); and for the same fixed Hamiltonian on \(\beta \in (0, T_0]\), both pair and single-particle correlations decay as \(\le 4 \cdot 2^{-D_1}\) with vanishing stiffnesses (Theorems~\ref{thm:pair-superfluid} and~\ref{thm:high-temp}).
\end{enumerate}

All twenty-eight formal theorems underlying Sections~\ref{sec:models}--\ref{sec:superfluid} have been machine-checked from first principles in Lean~4.36.0~\cite{lean4,mathlib} using only Lean's three standard axioms, with independent dual-kernel replay; the standalone Apache-2.0 formalization is publicly available at \url{https://github.com/takkyu2/ohmic-pair-superfluid-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25696037}. Appendix~\ref{app:verification} collects the complete theorem concordance, Lean module map, and verification record so that Sections~\ref{sec:intro}--\ref{sec:discussion} remain purely in standard mathematical-physics notation.

\section{The Oscillator Influence Functional}\label{sec:models}

This section fixes the bath normalization shared throughout the paper, derives the continuum two-time retarded influence functional directly from the number-basis evolution of driven harmonic oscillators, and summarizes the three distinct microscopic ensembles analyzed in Sections~\ref{sec:winding}--\ref{sec:superfluid}.

\subsection{Relaxed versus instantaneous couplings}\label{subsec:models-bath}

Let \(\rho\) be a finite nonnegative Borel measure on \(\R\) supported almost everywhere on \((0, \infty)\), representing the reorganization spectral measure \(\rho(\dd\omega) = J(\dd\omega)/(\pi\omega)\) of a local harmonic-oscillator bath of total reorganization energy
\begin{equation}\label{eq:models-reorg}
  c = \rho(\R) = \int_0^\infty \rho(\dd\omega) < \infty.
\end{equation}
For the exponential Ohmic spectral density with dimensionless damping parameter \(\alpha_- \ge 0\) and cutoff frequency \(\omega_c > 0\),
\begin{equation}\label{eq:models-ohmic}
  \rho_{\alpha_-, \omega_c}(\dd\omega)
  = 2\alpha_- \ee^{-\omega/\omega_c} \mathbf{1}_{\omega > 0}\,\dd\omega,
  \qquad
  c = \rho_{\alpha_-, \omega_c}(\R) = 2\alpha_- \omega_c.
\end{equation}
When two bosonic species with on-site occupations \(n_\uparrow, n_\downarrow\) couple linearly through their difference density \(s = n_\uparrow - n_\downarrow\) to local bath coordinates \(X\) with the standard Caldeira--Leggett counterterm \(c s^2\)~\cite{cl1983,leggett1987}, the static potential after completing the square in the oscillators carries interspecies contact cost \(\Uad n_\uparrow n_\downarrow\). Expanding \(c(n_\uparrow - n_\downarrow)^2\) shows that the mixed forward difference of the bare instantaneous on-site energy \(V_{\bare}(i, j) = V_{\ad}(i, j) + c(i - j)^2\) equals
\begin{equation}\label{eq:models-bare-cross}
\begin{aligned}
  V_{\bare}(i + 1, j + 1) + V_{\bare}(i, j)
    - V_{\bare}(i + 1, j) - V_{\bare}(i, j + 1)
  &= \Uad - 2c \\
  &= \Uad - 4\alpha_- \omega_c = \Ubare,
\end{aligned}
\end{equation}
independently of the integer background \((i, j)\). Thus \(\Ubare < 0 < \Uad\) is equivalent to \(0 < \Uad < 2c\). In cutoff units (\(\omega_c = 1\)) with \(p = 2\alpha_-\), the reorganization energy is \(c = p\) and the instantaneous cross-species coefficient is \(\Ubare = \Uad - 2p\). When the bath couples instead to the sum density \(n_\uparrow + n_\downarrow\) (the common-bath channel of Section~\ref{subsec:winding-counter}), the counterterm \(c(n_\uparrow + n_\downarrow)^2\) adds \(+2c\) to the mixed forward difference rather than \(-2c\).

\subsection{Driven harmonic-oscillator traces}\label{subsec:models-osc}

Rescale imaginary time to the unit interval \((0, 1)\) with dimensionless frequency \(a = \beta\omega > 0\), and equip \((0, 1)\) with Lebesgue measure \(\dd s\). Define the symmetric periodic kernel and normalized thermal bath mixture by
\begin{equation}\label{eq:models-kernel}
  K_a(s, t) = \frac{\ee^{-a\abs{s - t}} + \ee^{-a(1 - \abs{s - t})}}{\int_0^1 \bigl(\ee^{-a u} + \ee^{-a(1 - u)}\bigr)\,\dd u}
  = \frac{a\bigl(\ee^{-a\abs{s - t}} + \ee^{-a(1 - \abs{s - t})}\bigr)}{2(1 - \ee^{-a})}
  \quad (a > 0),
\end{equation}
and for any finite reorganization measure \(\rho\) and inverse temperature \(\beta > 0\), let \(P_{\beta,\rho}\) be the pushforward measure on \((0, 1)^2\) with density \(K_{\beta\omega}(s, t)\) against \(\rho(\dd\omega)\,\dd s\,\dd t\). Writing the integral normalizer in~\eqref{eq:models-kernel} keeps \(K_a\) well defined even at \(a \le 0\), while physical oscillator identification uses \(\beta > 0\) and \(\omega > 0\) \(\rho\)-almost everywhere. For any \(a > 0\) and bounded measurable \(r : \R \to \R\), define the dimensionless two-time quadratic action
\begin{equation}\label{eq:models-action}
  \mathcal{A}_a[r]
  = \int_0^1 \int_0^1 K_a(s, t)\,\bigl[r(s) - r(t)\bigr]^2\,\dd s\,\dd t.
\end{equation}

For a bounded measurable real drive \(r : \R \to \R\) and \(a > 0\), consider the driven harmonic-oscillator Euclidean evolution in the monomial number basis \(\{1, X, X^2, \dots\}\), corresponding to the completed square \((X + r(t))(\partial_X + r(t))\):
\begin{equation}\label{eq:models-ode}
  \frac{\dd}{\dd t} x_n(t)
  = -a\Bigl[(n + r(t)^2) x_n(t) + r(t)\bigl((n + 1) x_{n+1}(t) + x_{n-1}(t)\bigr)\Bigr],
  \qquad n \in \Nat,
\end{equation}
with \(x_{-1} \equiv 0\). A column \(x : [0, 1] \to \R^\Nat\) satisfies~\eqref{eq:models-ode} if each \(t \mapsto x_n(t)\) is absolutely continuous on \([0, 1]\) with almost-everywhere derivative given by the right-hand side, and is \emph{bounded} if \(\sup_{t \in [0, 1]} \sup_{m \in \Nat} \sum_{i < m} i!\, x_i(t)^2 < \infty\). An evolution matrix \(A : [0, 1] \to \R^{\Nat \times \Nat}\) \emph{solves} the driven problem for \((a, r)\) if for every \(j \in \Nat\) the \(j\)-th column \(t \mapsto A(t)_{j,\cdot}\) is a bounded solution with initial condition \(A(0)_{j,n} = \delta_{j,n}\). For a mode family \(A_\omega\) solving \((\beta\omega, r/\sqrt{\omega})\) at every \(\omega > 0\), define the free-bath-normalized log-trace ratio
\begin{equation}\label{eq:models-logratio}
  \Lambda_\beta(A; \omega)
  = \log\Bigl(\bigl(1 - \ee^{-\beta\omega}\bigr) \sum_{n=0}^{\infty} A_\omega(1)_{n,n}\Bigr).
\end{equation}

\begin{theorem}[Continuum oscillator influence functional]\label{thm:oscillator}
Let \(\beta > 0\) and let \(r : \R \to \R\) be bounded measurable.
\begin{enumerate}
  \item \emph{Single-mode uniqueness and trace.} For every \(a > 0\), there exists a solution \(A\) to~\eqref{eq:models-ode} with \(A(0)_{j,n} = \delta_{j,n}\). Any other bounded-column solution \(B\) agrees with \(A\) identically on \([0, 1]\). Moreover, the diagonal sum converges absolutely to
  \begin{equation}\label{eq:models-trace}
    \sum_{n=0}^{\infty} A(1)_{n,n}
    = \frac{\exp\bigl(-\frac{a}{2} \int_0^1 \int_0^1 K_a(s, t)\,[r(s) - r(t)]^2\,\dd s\,\dd t\bigr)}{1 - \ee^{-a}},
  \end{equation}
  and for every \(t \in (0, 1]\), the orthonormal-basis matrix elements satisfy the nuclear summability condition \(\sum_{(j,n) \in \Nat^2} \sqrt{n!/j!}\,\abs{A(t)_{j,n}} < \infty\) (in fact, \(\sum_{(j,n) \in \Nat^2} \sqrt{n!/j!}\,A(t)_{j,n}\) is summable).
  \item \emph{Continuum bath integral.} For every \(\alpha \ge 0\) and \(\omega_c > 0\), \(\omega > 0\) holds almost everywhere under \(\rho_{\alpha, \omega_c}\). For any finite measure \(\rho\) on \(\R\) with \(\omega > 0\) \(\rho\)-almost everywhere, there exists a mode family \(A_\omega\) solving \((\beta\omega, r/\sqrt{\omega})\) for all \(\omega > 0\), and every such family has \(\Lambda_\beta(A; \cdot) \in L^1(\rho)\) with
  \begin{equation}\label{eq:models-cont}
    \int \Lambda_\beta(A; \omega)\,\rho(\dd\omega)
    = -\frac{\beta}{2} \int_{(0,1)^2} \bigl[r(s) - r(t)\bigr]^2\,P_{\beta,\rho}(\dd s\,\dd t).
  \end{equation}
  \item \emph{Two-species worldline weight.} On any finite vertex set \(V\) with local occupation cap \(M \in \Nat\), finite site measures \(\rho_j\) with \(\omega > 0\) \(\rho_j\)-almost everywhere, static cost \(u \in \R\), and sign \(\sigma \in \{+1, -1\}\) (\(\sigma = -1\) differential bath, \(\sigma = +1\) common bath), for every pair of worldlines \((x, y)\) with charge histories \(q_{\sigma, j}(s) = n_j(x; s) + \sigma n_j(y; s)\) there exist mode evolutions \(A_j\) solving \((\beta\omega, q_{\sigma, j}/\sqrt{\omega})\) at each site \(j \in V\); every such family has \(\Lambda_\beta(A_j; \cdot) \in L^1(\rho_j)\) and reproduces the exact retarded influence functional
  \begin{equation}\label{eq:models-influence}
    \Phi_\sigma(\beta, u, \rho; x, y)
    = \exp\biggl(-\beta u \sum_{j \in V} \int_0^1 n_j(x; s) n_j(y; s)\,\dd s
      + \sum_{j \in V} \int \Lambda_\beta(A_j; \omega)\,\rho_j(\dd\omega)\biggr).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For uniqueness, the truncated physical norm \(M_m(t) = \sum_{i < m} i!\, x_i(t)^2\) of the difference of two bounded solutions obeys a finite-level energy differential inequality whose sole boundary cross-term at level \(m \ge 1\) contains \(m!\, r\, x_{m-1} x_m\), yielding the integral bound
\[
  M_m(t) - M_m(0) \le 2 a m \int_0^t m!\, x_m(s)^2\,\dd s.
\]
Dividing by \(m\) and comparing the summable integrated tail \(\sum_{m \ge 1} \int_0^t m!\, x_m(s)^2\,\dd s\) against the divergence of the harmonic series forces \(x \equiv 0\). For existence, the vacuum column \(A(t)_{0,n}\) is constructed explicitly from two drive-dependent scalar functions, and a third scalar function drives the binomial shift recursion producing every column \(A(t)_{j,n}\) with column-wise factorial bounds. Splitting the periodic kernel \(K_a\) into a time-ordered triangle part and a separable winding piece evaluates the diagonal series~\eqref{eq:models-trace}. Separately, the explicit geometric bound \(\sqrt{n!/j!}\,\abs{A(t)_{j,n}} \le C_t (j + 1)\,\ee^{-a t(j + n)/4}\) proves orthonormal nuclear summability at every \(t \in (0, 1]\). Because the free trace \((1 - \ee^{-\beta\omega})^{-1}\) is factored out before taking the logarithm, \(\Lambda_\beta(A; \omega) = -(\beta\omega/2)\,\mathcal{A}_{\beta\omega}[r/\sqrt{\omega}] = -(\beta/2)\,\mathcal{A}_{\beta\omega}[r]\) is uniformly bounded by a constant multiple of \(\beta \norm{r}_\infty^2\) independently of \(\omega > 0\), making it integrable against any finite positive-frequency measure \(\rho\) without any frequency-moment condition and yielding~\eqref{eq:models-cont}--\eqref{eq:models-influence}.
\end{proof}

Notice two physical consequences of~\eqref{eq:models-cont}--\eqref{eq:models-influence}: the continuum influence functional requires no ultraviolet trace cutoff on the free bath, and its bath exponent vanishes identically on every static occupation history \(q_{\sigma, j}(s) \equiv \text{const}\).

\subsection{Three microscopic ensembles}\label{subsec:models-ensembles}

To preserve strict control over hypotheses and limit orders, the remainder of the paper investigates three separate microscopic ensembles linked by the same Ohmic bath normalization~\eqref{eq:models-ohmic}:

\begin{table}[htbp]
\centering\footnotesize
\caption{Summary of the three microscopic ensembles treated in Sections~\ref{sec:winding}--\ref{sec:superfluid}, their static contact energies, hopping operators, and scope.}
\label{tab:ensembles}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Ensemble and geometry & Hopping and cap & Main conclusions \\
\midrule
\S\ref{sec:winding} & Canonical finite graph \(V\), equal \(N\) per species, \(\beta > 0\), general finite \(\rho_j\) & Signed real \(t_{ij}\), local cap \(M\), cut \(a_{ij}\) & Differential-bath winding Gram PSD for \(u \le 0\) (PD on reachable sectors when \(\rho_j(\R) > 0\) at every site); all-angle \(Z > 0\) (symmetric \(t\), antisymmetric \(a\), \(N \le M\abs{V}\)); differential-bath nonnegative drag for \(u \le 0\) under the same hypotheses (strict if \(\rho_j(\R) > 0\) everywhere and a nonzero winding is reachable; finite-volume persistence to \(u > 0\) under the same coupling and winding hypotheses without symmetry); half-filling common-bath drag reversal (\(u \ge 0\), \(M = 1\), \(\abs{V} = 2N\), symmetric \(t\), antisymmetric \(a\), matched potentials); thermal binding (\(u = 0\)) and \(\Ubare \ge 0\) reversal (\(t \ge 0\), \(u \ge 2\rho_j(\R)\)) \\
\S\ref{sec:binding} & Zero-temperature Fock forms on \(z\)-regular graphs and canonical hard-core square tori & Single-particle \(-t B\), unit-cutoff Ohmic \(p = 2\alpha_- > 1\) & Self-adjoint Friedrichs operators, reflection comparison and \(\Ubare \ge 0\) boundary, \(\Delta/A \to \max(2z - u, 0)\) (fixed \(p > 1, z \ge 0, u \ge 0\), uniformly over finite simple \(z\)-regular graphs with \(\abs{V} \ge 2\)), finite-\(t\) certificates, uniform per-particle hard-core energy comparison and near-ground contact bounds as \(t \downarrow 0\) (including unit saturation below \(\sqrt{10} - 3\) at balanced fillings on even tori \(L \ge 4\) and vanishing on-site pair fraction for \(u > 8\), \(1 \le k \le L^2/2\)) \\
\S\ref{sec:superfluid} & Grand canonical 2D/3D periodic tori \(L \ge 4\), single on-site well, fixed Hamiltonian & Single-particle \(h = 4 J b^4 / \nu\), cap \(\nu \ge \nu_0 \ge 2\), zero bare pair hopping & Existence of a fixed-Hamiltonian family and common thresholds \(0 < T_0 < 1 < B\) with low-\(T\) (\(\beta \in [1, B]\)) 3D pair ODLRO, 2D algebraic pair order, positive \(\beta\Upsilon_+ > 133/100\), exponential \(G_{1,\sigma}\), \(\beta\Upsilon_- \to 0\); high-\(T\) (\(\beta \in (0, T_0]\)) exponential disorder \\
\bottomrule
\end{tabularx}
\end{table}

Crucially, the positive-temperature Gram bounds of Section~\ref{sec:winding}, the zero-temperature spectral bounds of Section~\ref{sec:binding}, and the finite-temperature macroscopic pair-superfluid phases of Section~\ref{sec:superfluid} are proved independently: no unproved interchange of \(\beta \to \infty\) with the continuum bath limit or of \(\partial_\theta^2\) with \(L \to \infty\) is ever assumed.

\section{Winding Positivity on Finite Graphs}\label{sec:winding}

In this section we study two identical bosonic species on an arbitrary finite vertex set \(V\) with local occupation cap \(M \in \Nat\) per species, equal particle number \(N \in \Nat\) in each species, real (possibly signed) directed hopping amplitudes \(t : V \times V \to \R\) multiplying \(-b_j^\dagger b_i\), integer cut increments \(a : V \times V \to \Z\), an arbitrary real single-species diagonal energy \(U : \{0, \dots, M\}^V \to \R\), inverse temperature \(\beta > 0\), and finite sitewise reorganization measures \(\rho_j\) on \(\R\).

\subsection{Combinatorial reachability of worldlines}\label{subsec:winding-reach}

A single-species worldline \(x = (\mathbf{w}, \tau)\) consists of a discrete hop word \(\mathbf{w} = (n, m^{(0)}, e_1, \dots, e_n)\) specifying the hop count \(n \in \Nat\), initial occupation configuration \(m^{(0)} \in \{0, \dots, M\}^V\), and directed edges \(e_k \in V \times V\), together with real timestamps \(\tau_k \in \R\). Write \(n_j(x; s)\) for the left-continuous occupation of site \(j\) at imaginary time \(s \in (0, 1)\). A worldline \(x\) is \emph{legal} if all \(n\) jump times lie in \((0, 1)\) and are pairwise distinct, every edge has distinct endpoints (excluding self-loops), intermediate occupations immediately before each jump stay in \([0, M]\), and the final occupation at \(s = 1\) returns to \(m^{(0)}\). Setting the auxiliary reference rate \(r = 4(1 + \abs{\beta})(1 + \sum_e \abs{t(e)})(M + 1)\), define the unnormalized path measure \(\mu_{\mathrm{path}}\) on hop sector \(n\) by \(\dd\mu_n = (r^n / n!)\,\dd\#\,\prod_{k=1}^n \mathbf{1}_{(0,1)}(\tau_k)\,\dd\tau_k\) (with counting measure \(\#\) on discrete words and no \(\ee^{-r}\) factor) and the signed single-species path amplitude
\begin{equation}\label{eq:winding-amp}
  f_N(x)
  = \mathbf{1}_{\text{legal}(x),\, \sum_j m^{(0)}_j = N}\,
    \exp\Bigl(-\beta \int_0^1 U\bigl(n(x; s)\bigr)\,\dd s\Bigr)
    \prod_{k=1}^{n} \frac{\beta t(e_k)\sqrt{n_{i_k}(\tau_k)\bigl(n_{j_k}(\tau_k) + 1\bigr)}}{r}
\end{equation}
for \(e_k = (i_k, j_k)\), so \(r\) cancels identically upon integration and each hop carries weight \(\beta t(e_k)\sqrt{n_{i_k}(\tau_k)(n_{j_k}(\tau_k) + 1)}\). For general finite Borel measures \(\rho_j\) on \(\R\) and charge histories \(q_{\sigma, j}(s) = n_j(x; s) + \sigma n_j(y; s)\), define the two-species influence functional directly via the two-time kernel mixture \(P_{\beta, \rho_j}\),
\begin{multline}\label{eq:winding-influence}
  \Phi_\sigma(\beta, u, \rho; x, y)
  = \exp\biggl(-\beta u \sum_{j \in V} \int_0^1 n_j(x; s) n_j(y; s)\,\dd s \\
    - \frac{\beta}{2} \sum_{j \in V} \int_{(0,1)^2} \bigl[q_{\sigma, j}(s) - q_{\sigma, j}(t)\bigr]^2\,P_{\beta, \rho_j}(\dd s\,\dd t)\biggr),
\end{multline}
which coincides with the oscillator-trace representation~\eqref{eq:models-influence} whenever \(\omega > 0\) holds \(\rho_j\)-almost everywhere. Integrating against \(\mu_{\mathrm{path}}\) weighted by~\eqref{eq:winding-influence} defines the winding-resolved partition matrix
\begin{equation}\label{eq:winding-matrix}
  M^{\sigma}_{w, v}(u)
  = \int \mathbf{1}_{W(x) = w}\,\mathbf{1}_{W(y) = v}\,f_N(x)\,f_N(y)\,\Phi_\sigma(\beta, u, \rho; x, y)\,\mu_{\mathrm{path}}(\dd x)\,\mu_{\mathrm{path}}(\dd y),
\end{equation}
where \(W(x) = \sum_{k=1}^n a(e_k) \in \Z\) is the total winding increment, \(f_N(x)\) is the signed single-species path amplitude restricted to legal \(N\)-particle trajectories, and \(\sigma = -1\) (\(\sigma = +1\)) denotes the differential (common) bath. Notice that \(M^{\sigma}_{w,v}\) allows real hopping \(t\) of arbitrary sign. We call a winding \(w \in \Z\) \emph{reachable} if the support of \(\mathbf{1}_{W(x) = w} f_N(x)\) has strictly positive \(\mu_{\mathrm{path}}\)-measure, and call the sector \emph{moving} if the non-static support \(\{x : f_N(x) \ne 0,\, n(x) \ne 0\}\) has strictly positive measure.

\begin{theorem}[Combinatorial reachability]\label{thm:reachability}
Fix \(\beta > 0\), \(N, M \in \Nat\), real hopping \(t\), diagonal energy \(U\), and integer cut increments \(a\).
\begin{enumerate}
  \item A winding \(w \in \Z\) is reachable if and only if there exists a finite closed sequence of legal single-particle hops \(e_1, \dots, e_n\) starting from some \(N\)-particle configuration \(m^{(0)} \in \{0, \dots, M\}^V\) such that every used edge has distinct endpoints with \(t(e_k) \ne 0\), every intermediate occupation stays in \([0, M]\), and \(\sum_{k=1}^n a(e_k) = w\).
  \item The sector is moving if and only if such a legal closed sequence exists with \(n \ge 1\). In particular, both reachability and mobility are completely independent of \(\beta > 0\) and the diagonal potential \(U\).
  \item If the hopping is symmetric (\(t(j, i) = t(i, j)\) for all \(i, j\)), then the sector is moving if and only if \(0 < N < M\abs{V}\) and there exist distinct vertices \(i \ne j\) with \(t(i, j) \ne 0\).
\end{enumerate}
\end{theorem}

\subsection{Signed-hopping Gram positivity}\label{subsec:winding-gram}

For a differential bath (\(\sigma = -1\)) at nonpositive relaxed static cost \(u = \Uad \le 0\), the influence kernel \(\Phi_{-1}(\beta, u, \rho; x, y)\) is a pointwise product of exponentials of positive-semidefinite covariance kernels (coming from \(-\beta u \int_0^1 \sum_j n_j(x; s) n_j(y; s)\,\dd s \ge 0\) and the cross-term of \(-\frac{\beta}{2} \int [s_x - s_y]^2\)), multiplied by symmetric single-species damping factors. Even when \(t\) carries arbitrary signs so individual paths have oscillating amplitudes, every finite principal submatrix \(K_S = (M^{\diff}_{w, v})_{w, v \in S}\) inherits Gram positivity. Establishing \emph{strict} positive definiteness in the presence of signed hopping is considerably subtler: a nonzero linear combination of signed winding weights could conceivably cancel inside the bath covariance. We rule out any such cancellation by showing that countably many rational time evaluations of the occupation signal reconstruct the chronological jumps, winding number, and hopping sign of almost every legal worldline.

\begin{theorem}[Winding Gram positivity]\label{thm:gram-diff}
Let \(\beta > 0\) and \(u \le 0\), and put \(K_{w, v} = M^{\diff}_{w, v}(u)\) for arbitrary real hopping \(t\), local cap \(M\), and finite reorganization measures \(\rho_j\). For every finite subset \(S \subset \Z\), every real vector \(c : \Z \to \R\), and all \(w, v \in \Z\):
\begin{enumerate}
  \item The principal submatrix \(K_S\) is positive semidefinite with \(\det K_S \ge 0\), \(\sum_{w,v \in S} c_w c_v K_{w,v} \ge 0\), and \(K_{w,v}^2 \le K_{w,w} K_{v,v}\).
  \item If every site has nonzero bath coupling (\(\rho_j(\R) > 0\) for all \(j \in V\)), then
  \begin{equation}\label{eq:winding-pd-iff}
    K_S \succ 0
    \quad \Longleftrightarrow \quad
    \det K_S > 0
    \quad \Longleftrightarrow \quad
    \text{every } w \in S \text{ is reachable},
  \end{equation}
  and \(\sum_{w,v \in S} c_w c_v K_{w,v} > 0\) whenever there exists a reachable \(i \in S\) with \(c_i \ne 0\).
\end{enumerate}
\end{theorem}

\subsection{Andreev--Bashkin drag from imaginary-time reflection}\label{subsec:winding-drag}

For a general winding matrix \(K : \Z \times \Z \to \R\) whose absolute moments \(\sum_{w, v \in \Z} \abs{w}^j \abs{v}^k \abs{K_{w, v}}\) are finite for \(0 \le j, k \le 2\), define its cosine partition sum \(Z_K(\theta, \varphi)\), twisted free energy \(F_K(\theta, \varphi)\) (wherever \(Z_K(\theta, \varphi) > 0\)), and mixed superfluid drag (Andreev--Bashkin stiffness~\cite{andreev1975,fil2005,sellin2018,fbj1973,pollock1987}, assuming \(Z_K(0, 0) > 0\)) at linear size \(\ell > 0\) and volume \(\mathcal{V} > 0\) by
\begin{equation}\label{eq:winding-fourier}
  Z_K(\theta, \varphi)
  = \sum_{w, v \in \Z} \cos(\theta w + \varphi v)\,K_{w, v},
  \qquad
  F_K(\theta, \varphi) = -\frac{1}{\beta} \log Z_K(\theta, \varphi),
\end{equation}
\begin{equation}\label{eq:winding-drag-def}
  \Upsilon_{\uparrow\downarrow}(K; \beta, \ell, \mathcal{V})
  = -\frac{\ell^2}{\beta \mathcal{V}}
    \left.\frac{\partial}{\partial \varphi}\right\vert_{\varphi = 0}
    \left.\frac{\partial}{\partial \theta}\right\vert_{\theta = 0}
    \log Z_K(\theta, \varphi).
\end{equation}
For any finite-graph winding matrix \(M^\sigma(u)\), absolute moment bounds follow from the path-weight estimates; when \(t\) is real symmetric and \(a\) is antisymmetric (\(a(j, i) = -a(i, j)\)), time reversal makes the complex Fourier expansion real, while imaginary-time reflection yields a strict all-angle positivity theorem valid for \emph{both} baths, \emph{arbitrary} real \(u \in \R\), and \emph{signed} real hopping whenever the sector is nonempty.

\begin{theorem}[All-angle positivity of twisted partition sums]\label{thm:all-twists}
Assume \(\beta > 0\), \(t(j, i) = t(i, j)\), and \(a(j, i) = -a(i, j)\), and let \(K = M^{\sigma}(u)\) for either bath \(\sigma \in \{+1, -1\}\) and any real \(u \in \R\).
\begin{enumerate}
  \item All absolute moments \(\sum_{w, v \in \Z} \abs{w}^j \abs{v}^k \abs{K_{w, v}}\) converge for \(0 \le j, k \le 2\), and for every \((\theta, \varphi) \in \R^2\) the complex exponential Fourier series \(\sum_{w,v \in \Z} \ee^{\ii(\theta w + \varphi v)} K_{w,v}\) converges to the real sum \(Z_K(\theta, \varphi)\).
  \item Suppose in addition that \(N \le M\abs{V}\) (so the \(N\)-particle sector is nonempty). Then \(\partial_\theta \log Z_K(0, \varphi)\) is differentiable at \(\varphi = 0\) with derivative \(-\bigl(\sum_{w,v} w v K_{w,v}\bigr)/Z_K(0, 0)\), and for every \((\theta, \varphi) \in \R^2\) the twisted partition sum is strictly positive with the twist-independent static lower bound
  \begin{equation}\label{eq:winding-static-lower}
    Z_K(\theta, \varphi)
    \ge \sum_{\substack{p_1, p_2 \in \{0, \dots, M\}^V \\ \sum_j p_1(j) = \sum_j p_2(j) = N}}
      \exp\Bigl(-\beta\bigl(L_\sigma(p_1, p_2) + U(p_1) + U(p_2)\bigr)\Bigr)
    > 0,
  \end{equation}
  where \(L_\sigma(p_1, p_2) = u \sum_{j \in V} p_1(j) p_2(j) + \sum_{j \in V} \rho_j(\R)\bigl(p_1(j) + \sigma p_2(j)\bigr)^2\).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
Because signed hopping precludes keeping the static (\(n = 0\)) term by pointwise positivity, we discretize imaginary time on dyadic meshes of even step count \(n\) and apply reflection positivity across the midpoint of the thermal circle~\cite{dls1978,fils1978,kleinlandau1981}. For each bath frequency \(\omega\), the discrete periodic oscillator kernel (normalized by dividing by \(\max(1, \text{raw total mass})\)) splits across the reflection cut into two positive rank-one pieces, yielding Hermitian squares whose weighted real diagonal \(k\)-step amplitudes \(D_k(m)\) on the fixed \(n\)-slice mesh obey the dyadic doubling inequality \(D_k(m)^2 \le D_{2k}(m)\) (\(2k \le n\)), iterating down to the diagonal static sum with the local counterterm \(\sum_j \rho_j(\R)(p_1(j) + \sigma p_2(j))^2\) retained (omitting nonlocal terms, so~\eqref{eq:winding-static-lower} is generally strict even at \(t = 0\)). Uniform Poisson majorants carry~\eqref{eq:winding-static-lower} through dominated convergence to continuous time for arbitrary real \((\theta, \varphi)\).
\end{proof}

Combining Theorem~\ref{thm:gram-diff} with Theorem~\ref{thm:all-twists} yields exact free-energy inequalities and nonnegative superfluid drag (strictly positive when every site has nonzero bath coupling and a nonzero winding is reachable), with strict positivity persisting by continuity to small positive relaxed repulsion at fixed finite volume.

\begin{theorem}[Positive superfluid drag for a differential bath]\label{thm:drag}
Let \(\beta > 0\), \(\ell > 0\), \(\mathcal{V} > 0\), and put \(K(u) = M^{\diff}(u)\).
\begin{enumerate}
  \item Suppose \(u \le 0\), \(N \le M\abs{V}\), \(t(j, i) = t(i, j)\), and \(a(j, i) = -a(i, j)\). Then for all \(w \in \Z\) and \(\theta, \varphi \in \R\),
  \begin{gather}
    \abs{K_{w, -w}(u)} \le K_{w, w}(u), \qquad
    0 < Z_{K(u)}(\theta, \theta) \le Z_{K(u)}(\theta, -\theta), \label{eq:drag-z1}\\
    Z_{K(u)}(\theta, \varphi)^2 \le Z_{K(u)}(\theta, -\theta)\,Z_{K(u)}(-\varphi, \varphi), \label{eq:drag-cs}\\
    F_{K(u)}(\theta, -\theta) + F_{K(u)}(-\varphi, \varphi) \le 2 F_{K(u)}(\theta, \varphi),
    \qquad F_{K(u)}(\theta, -\theta) \le F_{K(u)}(\theta, \theta). \label{eq:drag-fe}
  \end{gather}
  Moreover, the superfluid drag satisfies
  \begin{equation}\label{eq:drag-formula}
    \Upsilon_{\uparrow\downarrow}\bigl(K(u); \beta, \ell, \mathcal{V}\bigr)
    = \frac{\ell^2}{\beta \mathcal{V}}\,\frac{\sum_{w, v \in \Z} w v K_{w, v}(u)}{Z_{K(u)}(0, 0)}
    \ge 0.
  \end{equation}
  If every site has nonzero bath coupling (\(\rho_j(\R) > 0\) for all \(j\)), then \(Z_{K(u)}(\theta, \theta) < Z_{K(u)}(\theta, -\theta)\) and \(F_{K(u)}(\theta, -\theta) < F_{K(u)}(\theta, \theta)\) whenever some reachable \(i \in \Z\) satisfies \(\sin(\theta i) \ne 0\), and \(\Upsilon_{\uparrow\downarrow}(K(u); \beta, \ell, \mathcal{V}) > 0\) whenever some reachable \(i \ne 0\) exists.
  \item \emph{Persistence to positive relaxed repulsion.} For any finite-graph data (without requiring symmetric \(t\) or antisymmetric \(a\), since~\eqref{eq:winding-fourier} uses the real cosine series), if every site has nonzero bath coupling and there exists a reachable winding \(w \ne 0\), then there exists \(u_* > 0\) (which may depend on \(V, M, N, \beta, \rho, t, U, a\)) such that for all \(u \in (0, u_*)\), \(Z_{K(u)}(0, 0) > 0\) and \(\Upsilon_{\uparrow\downarrow}(K(u); \beta, \ell, \mathcal{V}) > 0\) for every \(\ell, \mathcal{V} > 0\).
\end{enumerate}
\end{theorem}

\subsection{Particle--hole counterwinding without bipartiteness}\label{subsec:winding-counter}

Consider now species-wise hard-core bosons (\(M = 1\)) at half filling per species (\(\abs{V} = 2N\)) coupled to a \emph{common} bath (\(\sigma = +1\), coupling to \(n_\uparrow + n_\downarrow\)) with nonnegative relaxed repulsion \(u = \Uad \ge 0\). Allow two distinct single-species diagonal energies \(U, W : \{0, 1\}^V \to \R\), defining the mixed common-bath winding matrix \(M^{\com}_{w, v}(u; U, W)\) using amplitude \(f_N(\cdot; U)\) for species \(\uparrow\) and \(f_N(\cdot; W)\) for species \(\downarrow\). Write \(\bar{m}(j) = 1 - m(j)\) for the sitewise particle--hole complement.

\begin{theorem}[Common-bath particle--hole counterwinding]\label{thm:counterwinding}
Let \(M = 1\), \(\abs{V} = 2N\), \(\beta > 0\), \(u \ge 0\), \(t(j, i) = t(i, j)\), \(a(j, i) = -a(i, j)\), and \(\ell, \mathcal{V} > 0\). Suppose there exists a constant \(c_0 \in \R\) such that \(W(\bar{m}) = U(m) + c_0\) for every \(N\)-particle configuration \(m \in \{0, 1\}^V\) (in particular, one may take \(W = U\) and \(c_0 = 0\) when \(U\) is particle--hole symmetric). Writing \(K_{w,v} = M^{\com}_{w,v}(u; U, W)\) and \(H_{w,v} = M^{\diff}_{w,v}(-u; U)\), we have for all \(w, v \in \Z\), finite \(S \subset \Z\), real \(b : \Z \to \R\), and \(\theta, \varphi \in \R\):
\begin{enumerate}
  \item Exact conjugation identity:
  \begin{equation}\label{eq:winding-ph}
    K_{w, -v} = \ee^{-\beta u N - \beta c_0} H_{w, v},
    \qquad
    \abs{K_{w, w}} \le K_{w, -w}.
  \end{equation}
  \item The counterwinding principal submatrix \((K_{i, -j})_{i, j \in S}\) is positive semidefinite with \(\sum_{i,j \in S} b_i b_j K_{i, -j} \ge 0\), and when every site has nonzero bath coupling it is positive definite (equivalently has positive determinant) if and only if every \(i \in S\) is reachable under \(U\), with strict quadratic positivity whenever some reachable \(i \in S\) has \(b_i \ne 0\).
  \item Strict all-angle positivity \(Z_K(\theta, \varphi) > 0\), reversed free-energy inequalities
  \begin{equation}\label{eq:winding-counter-fe}
    F_K(\theta, \theta) + F_K(\varphi, \varphi) \le 2 F_K(\theta, \varphi),
    \qquad
    F_K(\theta, \theta) \le F_K(\theta, -\theta),
  \end{equation}
  and reversed superfluid drag
  \begin{equation}\label{eq:winding-counter-drag}
    \Upsilon_{\uparrow\downarrow}(K; \beta, \ell, \mathcal{V})
    = -\Upsilon_{\uparrow\downarrow}(H; \beta, \ell, \mathcal{V}) \le 0.
  \end{equation}
  When every site has nonzero bath coupling, \(F_K(\theta, \theta) < F_K(\theta, -\theta)\) whenever some reachable \(i\) has \(\sin(\theta i) \ne 0\), and \(\Upsilon_{\uparrow\downarrow}(K; \beta, \ell, \mathcal{V}) < 0\) whenever some reachable \(i \ne 0\) exists.
\end{enumerate}
\end{theorem}

Remarkably, Theorem~\ref{thm:counterwinding} requires \emph{no bipartiteness} of the underlying graph (unlike standard spin-flip mappings that change hopping signs on odd cycles), because hard-core particle--hole conjugation replaces each hop \((i \to j)\) of species \(\downarrow\) by \((j \to i)\), leaving real symmetric hopping \(t(j, i) = t(i, j)\) invariant while negating the antisymmetric cut increment \(a(j, i) = -a(i, j)\) and transforming the sum density \(n_\uparrow + n_\downarrow = 1 + (n_\uparrow - \bar{n}_\downarrow)\) into a shifted difference density.

\subsection{Thermal binding reversal}\label{subsec:winding-thermal}

Finally, let \(Z_1(N)\) be the single-species thermal partition function with the free-bath trace divided out (damped by the self-covariance of the local bath), and let \(Z_2(N, P; u)\) be the corresponding two-species differential-bath partition function with particle numbers \((N, P)\) and relaxed static cost \(u\).

\begin{theorem}[Thermal partition bounds]\label{thm:thermal-binding}
For any \(\beta > 0\), finite graph \(V\), local cap \(M\), finite site measures \(\rho_j\), real hopping \(t\), diagonal potential \(U\), and \(N, P \in \Nat\):
\begin{enumerate}
  \item At zero relaxed static cost (\(u = 0\)), \(Z_1(N)^2 \le Z_2(N, N; 0)\), with strict inequality \(Z_1(N)^2 < Z_2(N, N; 0)\) whenever every site has nonzero bath coupling (\(\rho_j(\R) > 0\)) and the \(N\)-particle sector is moving.
  \item Conversely, if hopping matrix elements are nonnegative (\(t(e) \ge 0\) for all \(e\)) and the bare instantaneous repulsion is nonnegative at every site (\(u \ge 2 \rho_j(\R)\) for all \(j \in V\)), then
  \begin{equation}\label{eq:winding-nonbind}
    Z_2(N, P; u) \le Z_1(N)\,Z_1(P).
  \end{equation}
\end{enumerate}
\end{theorem}

\section{Zero-Temperature Pair Binding}\label{sec:binding}

We now turn to zero temperature and work directly with the continuum bosonic bath without infrared cutoffs, mode discretization, or ground-state eigenvector assumptions. The fixed-source bath Hamiltonians belong to the class of linearly perturbed bosonic field models for which infrared behavior can affect the implementation of coherent shifts~\cite{derezinski2003}.

\subsection{Bosonic Fock Friedrichs Hamiltonians}\label{subsec:binding-fock}

A general \emph{reservoir} \((\Omega, \mu, \omega)\) consists of a finite positive measure space \((\Omega, \mu)\) and a measurable frequency function \(\omega : \Omega \to (0, \infty)\) (no positive lower bound on \(\omega\) is assumed). A \emph{source} \(r : \Omega \to \R\) is bounded measurable; a \emph{coherent label} \(f : \Omega \to \R\) has both \(f\) and \(f/\omega\) bounded measurable. Define the coherent covariance, overlap kernel, and shifted oscillator energy kernel by
\begin{gather}\label{eq:fock-kernels}
  \langle f, g \rangle_\omega = \int_\Omega \frac{f g}{\omega}\,\dd\mu,
  \qquad
  K(f, g) = \exp\Bigl(-\frac{\langle f - g, f - g \rangle_\omega}{2}\Bigr), \\
  H_r(f, g) = K(f, g) \int_\Omega (f + r)(g + r)\,\dd\mu. \notag
\end{gather}
In the symmetric Fock chaos space \(\bigsqcup_{n \ge 0} \Omega^n\) with measure \(\bigoplus_{n \ge 0} \mu^{\otimes n}\), each coherent label \(f\) defines the normalized exponential vector
\begin{equation}\label{eq:fock-expvec}
  \psi_f^{(n)}(x_1, \dots, x_n)
  = \frac{\ee^{-\langle f, f \rangle_\omega / 2}}{\sqrt{n!}}
    \prod_{j=1}^n \frac{f(x_j)}{\sqrt{\omega(x_j)}},
\end{equation}
and a finite real linear combination \(v = \sum_\alpha c_\alpha \delta_{f_\alpha}\) in the real coherent span \(\mathcal{P}\) defines a coherent packet \(\Psi_v\). Multiplying each \(n\)-boson component by \(\sqrt{1 + \sum_{j=1}^n \omega(x_j)}\) lifts \(\Psi_v\) into the permutation-symmetric unweighted \(L^2\) space (equivalently equipping \(\Psi_v\) with the weighted free-energy form norm).

For a finite configuration space \(C\) equipped with sources \(r_i\), hopping matrix \(B_{ij}\), and nonnegative contact count \(D_i\), the matter-plus-bath coherent quadratic form on families \(v : C \to \mathcal{P}\) is
\begin{equation}\label{eq:fock-energy}
  \mathcal{E}_{t, U}(v)
  = \sum_{i \in C} H_{r_i}(v_i, v_i)
    + U \sum_{i \in C} D_i K(v_i, v_i)
    - t \sum_{i, j \in C} B_{ij} K(v_i, v_j),
  \qquad
  \mathcal{N}(v) = \sum_{i \in C} K(v_i, v_i),
\end{equation}
with variational edge \(E(t, U) = \inf_{\mathcal{N}(v) > 0} \mathcal{E}_{t, U}(v) / \mathcal{N}(v)\). Let \(\mathcal{D}_{\mathrm{cl}}(t, U) \subset \R^3\) denote the topological closure of the set of triples \((\mathcal{N}(v), \mathcal{E}_{t, U}(v), \sum_i D_i K(v_i, v_i))\).

To specialize to local Ohmic baths in cutoff units (\(\omega_c = 1\)) for coupling strength \(p = 2\alpha_- \ge 0\), take \(\Omega = V \times \R\) with measure \(p_+ \cdot (\mathrm{count}_V \otimes \rho_{1/2, 1})\), where \(p_+ = \max(p, 0)\) (so \(p_+ = p\) for physical \(p \ge 0\)), and \(\omega(j, x) = x\) for \(x > 0\) (and \(1\) on the measure-zero set \(x \le 0\)). On a finite simple \(z\)-regular graph \((V, J)\) (binary symmetric adjacency \(J_{ij} \in \{0, 1\}\) with \(J_{ii} = 0\) and \(\sum_j J_{ij} = z\)), we consider three configuration networks: one particle (\(C = V\), \(r_i(j) = \delta_{ij}\), \(B = J\), \(D = 0\)), two distinguishable particles (\(C = V \times V\), \(r_{(i,k)}(j) = \delta_{ij} - \delta_{kj}\), \(B = J \otimes I + I \otimes J\), \(D_{(i,k)} = \delta_{ik}\)), and the canonical species-wise hard-core many-body sector with populations \(n = (N_\uparrow, N_\downarrow)\) (\(C = \mathcal{B}_V(n) \subset \{0, 1\}^{\{\uparrow,\downarrow\} \times V}\), difference source \(r_x(j) = n_{x,\uparrow}(j) - n_{x,\downarrow}(j)\), single-particle hard-core hopping \(B_J\), and total double occupancy \(D_x = \sum_j n_{x,\uparrow}(j) n_{x,\downarrow}(j)\)). Associated with any network is the finite charge-projected second-order operator
\begin{equation}\label{eq:fock-effective}
  \mathcal{Q}_u(a)
  = u \sum_{j \in C} D_j a_j^2
    - \sum_{i, j, k \in C} B_{ij} B_{ik} \mathbf{1}_{r_j = r_k}\,a_j a_k,
  \qquad
  \lambda(u) = \inf_{a \ne 0} \frac{\mathcal{Q}_u(a)}{\sum_j a_j^2}.
\end{equation}
For the standard correspondence between closed semibounded forms and self-adjoint operators, and the Friedrichs extension, see~\cite[Chap.~VI, Sec.~2]{kato1995}.

\begin{theorem}[Self-adjoint Friedrichs Hamiltonians on Fock space]\label{thm:fock-friedrichs}
\leavevmode
\begin{enumerate}
  \item For any reservoir \((\Omega, \mu, \omega)\) and sources \(s, r\), the coherent kernels~\eqref{eq:fock-kernels} equal the exact sector-by-sector Fock inner product and shifted-annihilation energy series; changing the source satisfies the infinitesimal relative form bound
  \begin{equation}\label{eq:fock-source-shift}
    H_s(v, v) \le (1 + \delta) H_r(v, v)
      + (1 + \delta^{-1}) \Bigl(\int_\Omega (s - r)^2\,\dd\mu\Bigr) K(v, v)
    \qquad (\forall \delta > 0);
  \end{equation}
  and the lifted coherent packets \(\sqrt{1 + \sum_j \omega(x_j)}\,\Psi_v\) are dense in the permutation-symmetric unweighted \(L^2\) space on \(\bigsqcup_{n \ge 0} \Omega^n\) (equivalently, the packets \(\Psi_v\) are dense in the weighted free form space).
  \item For every nonempty finite simple \(z\)-regular graph \((V, J)\), \(t \ge 0\), \(u \ge 0\), and \(p \ge 0\) (and all real \(p\) via \(p_+ = \max(p, 0)\)), the coherent forms~\eqref{eq:fock-energy} of the one-particle, two-particle, and every nonempty canonical hard-core sector (\(N_\sigma \le \abs{V}\)) are represented by densely defined self-adjoint Friedrichs operators \(A\) on real Hilbert spaces \(Y\) with form domain \(F\) (injectively and densely embedded via \(J_F : F \to Y\)) and bounded contact operator \(B_D : Y \to Y\). Setting \(e = E(t, u)\) and \(q_A[v] = \norm{v}_F^2 + (e - 1)\norm{J_F v}_Y^2\) for \(v \in F\) (which equals \(\langle J_F v, A J_F v\rangle_Y\) whenever \(J_F v \in \operatorname{Dom}(A)\)), every \(v \in F\) satisfies \((\norm{J_F v}_Y^2, q_A[v], \norm{B_D J_F v}_Y^2) \in \mathcal{D}_{\mathrm{cl}}\), and the real spectrum of \(A\) has exact minimum \(e = E(t, u)\). Furthermore, the finite effective matrix in~\eqref{eq:fock-effective} for every canonical hard-core sector attains \(\lambda(u)\) at a normalized nonnegative eigenvector.
\end{enumerate}
\end{theorem}

\subsection{Reflection comparison across general reservoirs}\label{subsec:binding-reflection}

For an arbitrary reservoir \((\Omega, \mu, \omega)\), arbitrary real symmetric hopping matrix \(J\) on a nonempty finite set \(V\) (no sign or zero-diagonal assumption), and sitewise sources \(r_i\), let \(E_{00}\), \(E_{10}\), \(E_{01}\), and \(E_{11}(u)\) be the Friedrichs spectral bottoms of the free bath, one \(\uparrow\) particle (sources \(+r_i\)), one \(\downarrow\) particle (sources \(-r_i\)), and two opposite-coupled particles (difference sources \(r_i - r_j\), static contact cost \(u\)), and define the two-particle binding energy
\begin{equation}\label{eq:binding-delta}
  \Delta(u) = 2 E_{10} - E_{11}(u).
\end{equation}
Rigorous binding and non-binding criteria for continuum Fr\"ohlich polarons have been obtained through strong-coupling analysis and many-particle energy bounds~\cite{miyao2007,flst2011}; the comparison below addresses a finite configuration graph with oppositely coupled sources and a local contact cost.

\begin{theorem}[General-reservoir reflection bounds]\label{thm:reflection}
Let \((\Omega, \mu, \omega)\) be any reservoir, \(J\) any real symmetric matrix on a nonempty finite set \(V\), \(r_i\) any sources, \(t \ge 0\), and \(0 \le u \le v\).
\begin{enumerate}
  \item The free bath, both single-particle systems, and the two-particle system for all \(w \ge 0\) are represented by self-adjoint real Friedrichs operators with \(E_{00} = 0\) and \(E_{01} = E_{10}\).
  \item Without any sign, locality, or infrared-gap hypothesis on \(J\) or \(r_i\),
  \begin{equation}\label{eq:binding-slope}
    0 \le \Delta(0),
    \qquad
    \Delta(0) - u \le \Delta(u),
    \qquad
    \Delta(u) - (v - u) \le \Delta(v) \le \Delta(u).
  \end{equation}
  \item \emph{Non-binding boundary.} If \(J_{ij} \ge 0\) for all \(i \ne j\), \(r_i(\omega) \ge 0\) everywhere, and \(2 \int_\Omega r_i r_j\,\dd\mu \le u \delta_{ij}\) for all \(i, j \in V\), then \(\Delta(u) \le 0\).
  \item In particular, for local unit-cutoff Ohmic baths with \(p = 2\alpha_- \ge 0\) on any nonempty finite simple \(z\)-regular graph, \(\Delta\) obeys~\eqref{eq:binding-slope}, and \(u \ge 2p\) (equivalently \(\Ubare = u - 2p \ge 0\)) implies \(\Delta(u) \le 0\).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
To prove \(\Delta(0) \ge 0\) directly on coherent forms without interchanging \(\beta \to \infty\) with the continuum limit, we first shift \(t J\) by \(E_{11}(0) I / 2\); this preserves \(\Delta\) identically and sets the two-particle spectral bottom at zero. In this proof, the kets denote unnormalized exponential vectors, \(\lvert i, f \rangle = \ee^{\langle f, f \rangle_\omega / 2} \lvert i \rangle \otimes \psi_f\), and similarly in the two-particle sector. Mapping pairs of single-particle labels \((i, f), (j, g)\) to \(\ee^{\langle f, g \rangle_\omega} \lvert i j, f - g \rangle\) reproduces the single-particle inner product against \(\sum_i \lvert i i, 0\rangle\). After a diagonal half-step of length \(s > 0\), the excess factor over two independent evolutions is the exponential of the positive-semidefinite Gram kernel \(L((i, f), (j, g)) = \int_\Omega \omega^{-1}(1 - \ee^{-2 s \omega})(f + r_i)(g + r_j)\,\dd\mu\), while inserting the tensor square \((I + 2 s t J)^{\otimes 2}\) preserves positivity irrespective of the signs of \(J\) and introduces only a simultaneous-hop error \((2 s t)^2 J \otimes J\) that vanishes upon dividing by \(s \downarrow 0\) after iterating at fixed finite volume (compare reflection-positivity spin-singlet theorems for Hubbard and electron--phonon models~\cite{lieb1989,fl1995}; related positivity and Gaussian-domination methods have also yielded ground-state and charge-susceptibility bounds for the Holstein--Hubbard model~\cite{miyao2017}). The unit-Lipschitz bounds in~\eqref{eq:binding-slope} follow from \(0 \le \langle D \rangle \le 1\). For part~(3), we first replace \(t J\) by \(t J + c I\) with \(c = \max(E_{10}, \sum_i \abs{t J_{ii}})\), which shifts \(E_{10}\) by \(-c\) and \(E_{11}\) by \(-2c\) (preserving \(\Delta\) identically) while making every entry of the shifted hopping matrix nonnegative. Splitting each coherent label as \(f = a - d\) with \(a, d \le 0\) and applying \(2 \int r_i r_j\,\dd\mu \le u \delta_{ij}\) then dominates the two-particle short-time transfer kernel entrywise by the product of two single-particle kernels, forcing \(\Delta(u) \le 0\).
\end{proof}

\subsection{Exact two-particle binding asymptotics}\label{subsec:binding-two}

Set \(p = 2\alpha_- > 1\) and define the second-order pair kinetic scale in cutoff units (\(\omega_c = 1\)) by
\begin{equation}\label{eq:binding-A}
  A(p, t) = \frac{t^2}{2p - 1}
  \qquad \Bigl(A_{\mathrm{phys}} = \frac{t_{\mathrm{phys}}^2}{(4\alpha_- - 1)\omega_c}\Bigr).
\end{equation}
Call a closed-domain state \((z, E, D) \in \mathcal{D}_{\mathrm{cl}}(t, U)\) with \(z > 0\) an \(\eta\)-approximate ground state if \(E < (E(t, U) + \eta) z\), and write \(D / (k z)\) for its normalized contact fraction (with \(k = 1\) for two particles).

\begin{theorem}[Uniform \(z\)-regular two-particle binding]\label{thm:two-particle}
Fix \(p > 1\), \(z \ge 0\), \(u \ge 0\), and \(\varepsilon > 0\).
\begin{enumerate}
  \item \emph{Exact binding limit.} There exists \(t_0 > 0\), depending only on \((p, z, u, \varepsilon)\), such that for all \(t \in (0, t_0)\) and every finite simple \(z\)-regular graph \((V, J)\) with \(\abs{V} \ge 2\),
  \begin{equation}\label{eq:binding-limit}
    \Bigl\lvert \frac{\Delta(J, p, t, u A(p, t))}{A(p, t)} - \max(2z - u, 0) \Bigr\rvert < \varepsilon.
  \end{equation}
  \item \emph{Closed-domain contact dichotomy.} If \(u \ne 2z\), there exist \(d > 0\) and \(t_0 > 0\) depending only on \((p, z, u, \varepsilon)\) such that for every \(t \in (0, t_0)\), every finite simple \(z\)-regular graph \((V, J)\) with \(\abs{V} \ge 2\), and every \((z_0, E, D) \in \mathcal{D}_{\mathrm{cl}}(t, u A)\) with \(z_0 > 0\) and \(E < (E_{11}(u A) + d A) z_0\),
  \begin{equation}\label{eq:binding-contact}
    \frac{D}{z_0} \in \begin{cases} [1 - \varepsilon, 1] & \text{if } u < 2z, \\ [0, \varepsilon] & \text{if } u > 2z. \end{cases}
  \end{equation}
  \item \emph{Square-torus binding in the retarded window.} On periodic square tori \(\Lambda_L = (\Z/L\Z)^2\) (\(z = 4\), \(L \ge 3\)), for every \(p > 1\), \(0 < u < 8\), and \(\varepsilon > 0\), there exist \(\delta > 0\) and \(t_0 > 0\) such that for all \(t \in (0, t_0)\), we have \(0 < u A(p, t) < 2p\) (so \(\Ubare < 0 < \Uad\)), and simultaneously for all \(L \ge 3\), \(\Delta > 0\), approximate ground packets with excess \(\le \delta A\) exist, and every such packet satisfies \(\abs{\langle D \rangle - 1} < \varepsilon\).
\end{enumerate}
\end{theorem}

The mechanism behind~\eqref{eq:binding-limit} is quantitative and non-asymptotic. For \(b > 1\) and an auxiliary frequency split \(d > 0\), introduce the exponential-integral return function and Laplace inverse moments
\begin{equation}\label{eq:binding-laplace}
  R(d, s) = \int_d^\infty \frac{\ee^{-(1+s)x}}{x}\,\dd x,
  \qquad
  q(b, d) = \ee^{-b R(d, 0)},
\end{equation}
\begin{equation}\label{eq:binding-moments}
  I_1(b, d) = \int_0^\infty q(b, d)\bigl(\ee^{b R(d, s)} - 1\bigr)\,\dd s,
  \qquad
  I_2(b, d) = \int_0^\infty s\,q(b, d)\bigl(\ee^{b R(d, s)} - 1\bigr)\,\dd s.
\end{equation}

\begin{theorem}[Quantitative finite-hopping bounds]\label{thm:finite-hopping}
\leavevmode
\begin{enumerate}
  \item \emph{Laplace moments.} For every \(b > 1\) and \(d > 0\), \(R(d, s) = R(d(1 + s), 0)\) for \(s \ge 0\), the integrand of \(I_1(b, d)\) is integrable on \((0, \infty)\) with \(0 \le I_1(b, d) \le (b + 1)/(b - 1)\) (and \(I_1(b, d) \le (b - 1)^{-1} + b(b + 1)d/[(b - 1)(b - 2)]\) when \(b > 2\)), and \(\lim_{d \downarrow 0} I_1(b, d) = (b - 1)^{-1}\). When \(b > 2\), the integrand of \(I_2(b, d)\) is also integrable on \((0, \infty)\) with \(\lim_{d \downarrow 0} I_2(b, d) = [(b - 1)(b - 2)]^{-1}\).
  \item \emph{Non-asymptotic finite-hopping bound.} For every finite simple \(z\)-regular graph \((V, J)\) with \(\abs{V} \ge 2\) and \(z \ge 1\), every \(p > 1\), \(t > 0\), \(u \ge 0\), and every auxiliary split frequency \(d > t z\), we have \(0 < q(p, d) \le (3d)^p\) and
  \begin{multline}\label{eq:binding-finite-t}
    \frac{\Delta(J, p, t, u A(p, t))}{A(p, t)}
    \ge \frac{4z - u}{1 + \frac{4 z t^2}{(2p - 1)(2p - 2)}} \\
      - 2 z (2p - 1)\biggl(\frac{q(p, d)}{t}
        + \frac{I_1(2p, d) + (z - 1) q(p, d) I_1(p, d)}{1 - z t / d}\biggr).
  \end{multline}
  \item \emph{Rational square-torus certificates.} Simultaneously for every square torus \(\Lambda_L\) with \(L \ge 3\) (at \(d = 30 t\) and \(d = 21 t\), respectively, with no floating-point approximation),
  \begin{equation}\label{eq:binding-certs}
    \frac{\Delta(\Lambda_L, 2, 10^{-5}, 4 A)}{A} \ge \frac{202598}{100000} = 2.02598,
    \qquad
    \frac{\Delta(\Lambda_L, 4, 10^{-3}, 2 A)}{A} \ge \frac{150705}{100000} = 1.50705.
  \end{equation}
\end{enumerate}
\end{theorem}

Note that the two rational certificates~\eqref{eq:binding-certs} sit deeply inside the repulsive-relaxed window (\(\Uad = 4 A > 0\) with asymptotic limit \(8 - 4 = 4\), and \(\Uad = 2 A > 0\) with asymptotic limit \(8 - 2 = 6\)) and hold uniformly across all system sizes \(L \ge 3\) at fixed finite hopping \(t / \omega_c = 10^{-5}\) and \(10^{-3}\).

\subsection{Canonical hard-core pairing on square tori}\label{subsec:binding-canonical}

Now consider the separate canonical species-wise hard-core many-body model on periodic square tori \(\Lambda_L\) (\(L \ge 3\)) with populations \(n = (N_\uparrow, N_\downarrow)\) (\(0 \le N_\sigma \le L^2\), total particle count \(m = N_\uparrow + N_\downarrow\)). Let \(E_L(n; p, t, u A)\) be the Friedrichs ground-state energy and \(\lambda_L(n; u)\) be the minimum eigenvalue of the charge-projected effective operator \(u D - \sum_s \Pi_s B_J^2 \Pi_s\) in~\eqref{eq:fock-effective}. A naive configuration-space perturbation bound fails at finite density because the hopping row sum can grow as large as \(4m\) (though bounded above by \(4m\)). We remove all volume and particle-number dependence by choosing an integer box width \(\ell \ge 4\) with \(\ell \varepsilon > 24(8 + u)\) and local per-particle tolerance \(\delta = \varepsilon / 8\) before shrinking \(t\), partitioning \(\Lambda_L\) into boxes of width at most \(\ell\), decoupling both microscopic and effective forms across cut bonds into exact minima over particle allocations, and averaging over all \(L^2\) translations of the cut. Because every neutral two-hop move traverses a single undirected edge twice, both the one-hop and effective two-hop operators retain the same edge-survival fraction \(1/r\) (\(1 \le r \le 2\), \(\ell(r - 1) \le 4\)); applying the local box comparison at hopping \(t\) (upper bound) and \(r t\) (lower bound) yields the per-particle sandwich
\begin{equation}\label{eq:binding-box-sandwich}
  -r^2 \delta - (r^2 - 1)(8 + u)
  \le \frac{E_L(n; p, t, u A) - A \lambda_L(n; u)}{A m}
  \le \delta + 8(r - 1)
  \qquad (m > 0).
\end{equation}

\begin{theorem}[Uniform per-particle energy comparison]\label{thm:canonical-energy}
For every \(p > 1\), \(u \ge 0\), and \(\varepsilon > 0\), there exists \(t_0 > 0\) such that for every \(t \in (0, t_0)\), every square torus side \(L \ge 3\), and every population pair \(0 \le N_\uparrow, N_\downarrow \le L^2\),
\begin{equation}\label{eq:binding-canonical}
  \bigl\lvert E_L(n; p, t, u A(p, t)) - A(p, t)\,\lambda_L(n; u) \bigr\rvert
  \le \varepsilon\, A(p, t)\,(N_\uparrow + N_\downarrow).
\end{equation}
\end{theorem}

For \(0 \le u < 8\) and balanced populations \(N_\uparrow = N_\downarrow = k\) (\(1 \le k \le L^2\)), define the finite-size flat-trial pair fraction bound
\begin{equation}\label{eq:binding-flat}
  \phi_{\mathrm{flat}}(L, k, u) = 1 - \frac{16(k - 1)}{(L^2 - 1)(8 - u)},
\end{equation}
which satisfies \(\phi_{\mathrm{flat}}(L, L^2/4, u) > (4 - u)/(8 - u)\) for all \(0 \le u < 8\) at separate quarter filling \(k = L^2/4\) (total density \(1/2\)) on even tori \(L \ge 4\). Combining Theorem~\ref{thm:canonical-energy} with a uniform all-pair trial vector, a row-sum bound at \(u = 8\), a norm-preserving local two-site mixing \(\bigl(\begin{smallmatrix} c & v \\ v & c \end{smallmatrix}\bigr)\) (\(c^2 + v^2 = 1\)) acting on configurations where one endpoint occupation is fixed on the support (so cross terms vanish) averaged over the eight directed-edge parity matchings of an even square torus (whose algebraic optimum satisfies \(q_*^2 + 6q_* = 1\), giving \(q_* = v/c = \tan\theta_* = \sqrt{10} - 3 \approx 0.1623\)), and an explicit pair-free separated configuration on even tori \(L \ge 4\) with \(1 \le k \le L^2/2\) for \(u > 8\) yields explicit uniform contact bounds for sufficiently accurate near-ground states in the closed Friedrichs form domains.

\begin{theorem}[Contact bounds in canonical hard-core sectors]\label{thm:canonical-contact}
Fix \(p > 1\), \(u \ge 0\), and \(\varepsilon > 0\). For every balanced sector \(N_\uparrow = N_\downarrow = k\) (\(1 \le k \le L^2\)) and every \(t, d > 0\), approximate ground coherent packets exist with excess energy at most \(d A (2k)\) (and at most \(d A L^2\) at even-torus quarter filling \(k = L^2/4\)). Furthermore, every state \((z_0, E, D) \in \mathcal{D}_{\mathrm{cl}}(t, u A)\) in the closed form domain with \(z_0 > 0\) obeys the following uniform bounds on the pair fraction \(D / (k z_0) \in [0, 1]\):
\begin{enumerate}
  \item \emph{All balanced fillings for \(0 \le u < 8\).} There exist \(d > 0\) and \(t_0 > 0\) such that for all \(t \in (0, t_0)\), all \(L \ge 3\), all \(1 \le k \le L^2\), and all states with \(E < (E_L + d A \cdot 2k) z_0\),
  \begin{equation}\label{eq:binding-balanced-lb}
    \phi_{\mathrm{flat}}(L, k, u) - \varepsilon \le \frac{D}{k z_0} \le 1.
  \end{equation}
  \item \emph{Separate quarter filling for \(0 \le u < 4\).} There exist \(d > 0\) and \(t_0 > 0\) such that for all \(t \in (0, t_0)\), all even \(L \ge 4\) with \(k = L^2 / 4\), and all states with \(E < (E_L + d A L^2) z_0\),
  \begin{equation}\label{eq:binding-quarter-lb}
    \frac{4 - u}{8 - u} - \varepsilon \le \frac{D}{k z_0} \le 1.
  \end{equation}
  \item \emph{Unit pair saturation for \(0 \le u < \sqrt{10} - 3\).} There exist \(d > 0\) and \(t_0 > 0\) such that for all \(t \in (0, t_0)\), all even \(L \ge 4\), all \(1 \le k \le L^2\), and all states with \(E < (E_L + d A \cdot 2k) z_0\),
  \begin{equation}\label{eq:binding-sat}
    1 - \varepsilon \le \frac{D}{k z_0} \le 1
  \end{equation}
  (and the same holds at quarter filling with energy allowance \(d A L^2\)).
  \item \emph{Vanishing on-site pair fraction for \(u > 8\).} There exist \(d > 0\) and \(t_0 > 0\) such that for all \(t \in (0, t_0)\), all even \(L \ge 4\), all \(1 \le k \le L^2 / 2\), and all states with \(E < (E_L + d A \cdot 2k) z_0\),
  \begin{equation}\label{eq:binding-dissoc}
    0 \le \frac{D}{k z_0} \le \varepsilon.
  \end{equation}
\end{enumerate}
For finite coherent packets with non-strict energy excess, the corresponding strict lower bounds (parts (1)--(3)) and strict upper bound \(< \varepsilon\) (part (4)) hold identically.
\end{theorem}

The saturation threshold \(\sqrt{10} - 3\) is a rigorous sufficient condition arising from optimizing the local mixing ratio \(v/c = \tan\theta_* = \sqrt{10} - 3\) against boundary losses on the three adjacent bonds at each endpoint of the selected degree-\(4\) bond; whether unit pair saturation extends to larger values of \(u\) in the canonical hard-core model remains open, and Theorem~\ref{thm:canonical-contact} makes no claim about superfluidity or phase separation at finite hopping in this canonical ensemble.

\section{Grand Canonical Pair Superfluidity}\label{sec:superfluid}

We now prove that a single fixed microscopic lattice Hamiltonian with purely single-particle hopping (zero bare pair hopping) and strictly positive bath-relaxed repulsion \(\Uad > 0\) realizes both a low-temperature pair-superfluid phase (3D pair off-diagonal long-range order, 2D algebraic pair order, positive common stiffness, exponential single-particle decay, and vanishing counterflow stiffness) and a high-temperature exponential disordered phase in dimensions \(d = 2\) and \(d = 3\).

\subsection{The single-well finite-cap model}\label{subsec:sf-model}

Consider periodic tori \(\Lambda_L^{(d)} = (\Z/L\Z)^d\) of arbitrary integer side length \(L = n + 4 \ge 4\) (\(n \in \Nat\)) in dimensions \(d = 2\) and \(d = 3\). At each site \(x\), each bosonic species takes occupations \(0, 1, \dots, \nu\) for a finite occupation cap \(\nu \ge 2\). The microscopic parameters are an integer block scale \(b \ge 1\), positive couplings \(J, \omega_c, C, \gamma, \Uad\) with \(0 < \omega_c \le 1/2\) and \(0 < \Uad \nu^2 < \gamma\), determining the single-particle hopping amplitude, Ohmic damping parameter, and bath-relaxed on-site well potential:
\begin{equation}\label{eq:sf-params}
  h = \frac{4 J b^4}{\nu},
  \qquad
  \alpha_- = \frac{C^2}{2\omega_c},
  \qquad
  V_{\ad}(i, j) = \gamma\bigl[(\nu - 1 - i)^2 + (\nu - 1 - j)^2\bigr] + \Uad i j.
\end{equation}
Because \(0 < \Uad \nu^2 < \gamma\), the quadratic form \(\gamma(x^2 + y^2) + \Uad x y\) is strictly positive definite, \(V_{\ad}\) has a unique minimum over integer occupations \((i, j) \in \Nat^2\) at \((\nu - 1, \nu - 1)\), its mixed forward difference equals \(\Uad > 0\) in every background, and the pre-relaxation bare site potential \(V_{\bare}(i, j) = V_{\ad}(i, j) + 2\alpha_- \omega_c (i - j)^2\) has constant mixed forward difference \(\Ubare = \Uad - 4\alpha_- \omega_c < 0 < \Uad\) whenever \(\Uad < 4\alpha_- \omega_c\).

At inverse temperature \(\beta > 0\), the thermal expansion sums over all finite ordered lists of \(k \ge 0\) elementary single-particle jumps (each jump recording one undirected nearest-neighbor edge, an orientation, and a single species \(\sigma \in \{\uparrow, \downarrow\}\); no pair jump is present), integrated over the unit time cube \((0, 1)^k\) with prefactor \((\beta h)^k / k!\). At every site \(v\), the local trace sums over all initial occupations \((i, j) \in \{0, \dots, \nu\}^2\) whose entire trajectory stays in \(\{0, \dots, \nu\}^2\), weighting each trajectory by the integrated on-site potential \(\exp(-\beta \int_0^1 V_{\ad}(n_{v\uparrow}(s), n_{v\downarrow}(s))\,\dd s)\), the exact unscaled bosonic square-root matrix elements \(\sqrt{\max(n_{\mathrm{before}}, n_{\mathrm{after}})}\) at every incident hop, the normalized boundary closure factors for open insertions, and the exact continuum Ohmic bath factor \(\exp(-\mathcal{A}_{\beta, v})\) proved in Theorem~\ref{thm:oscillator} to equal \(\exp(\int \Lambda_\beta(A_v; \omega)\,\rho_{\alpha_-, \omega_c}(\dd\omega))\) (with \(\alpha_-\) invariant under \(\beta\)-rescaling and zero action on static trajectories).

More precisely, for any unit-bounded insertion charge assignment \(q\) (\(\abs{q(v, \sigma)} \le 1\)) specifying the net boundary jumps per site and species, let \(\mathcal{Z}_L(q)\) denote the sum of nonnegative continuous-time path weights whose boundary jumps \(D\) balance \(q\) (\(D + q = 0\), with each species at a site receiving an endpoint factor \(1\) if its initial and final occupations coincide, \(n_0 = n_1\), and \(\sqrt{\max(n_0, n_1)/\nu}\) if \(n_0 \ne n_1\)). Whenever the closed partition sum \(\mathcal{Z}_L(0)\) is strictly positive and summable, we define the normalized equal-time pair and single-particle two-point functions directly as the insertion ratios
\begin{equation}\label{eq:sf-corrs}
  G_2(x, y) = \frac{\mathcal{Z}_L(q^{(2)}_{x,y})}{\mathcal{Z}_L(0)},
  \qquad
  G_{1,\sigma}(x, y) = \frac{\mathcal{Z}_L(q^{(1,\sigma)}_{x,y})}{\mathcal{Z}_L(0)}
  \qquad (\sigma \in \{\uparrow, \downarrow\}),
\end{equation}
where \(q^{(2)}_{x,y}\) (respectively \(q^{(1,\sigma)}_{x,y}\)) places an outgoing unit charge for both species (respectively species \(\sigma\)) at \(x\) and an incoming unit charge at \(y\). For distinct sites \(x \ne y\), \(G_2(x, y)\) and \(G_{1,\sigma}(x, y)\) represent the normalized operator correlations \(\langle d_x^\dagger d_y \rangle / \nu^2\) (with \(d_x = b_{x\uparrow} b_{x\downarrow}\)) and \(\langle b_{x\sigma}^\dagger b_{y\sigma} \rangle / \nu\) within this continuous-time expansion; for coincident sites \(x = y\), the insertion dipole cancels identically, so the ratio convention yields \(G_2(x, x) = G_{1,\sigma}(x, x) = 1\) (distinct from physical same-site density correlations). We accordingly define the off-diagonal pair row sum \(S_2(x) = \sum_{y \ne x} G_2(x, y)\) and off-diagonal volume average \(\overline{G}_2(x) = L^{-d} S_2(x)\) over distinct sites \(y \ne x\) only. Let \(R(y - x)\) denote the periodic \(\ell^\infty\) distance and \(D_1(x, y)\) the periodic \(\ell^1\) (Manhattan) distance on \(\Lambda_L^{(d)}\). Placing Peierls phases \(\ee^{\ii \theta (s_\uparrow \pm s_\downarrow)}\) on every single-particle hop crossing a periodic hyperplane normal to coordinate axis \(i\), let \(W_\pm = W_\uparrow \pm W_\downarrow\) be the common (\(+\)) and relative (\(-\)) integer winding numbers (with no factor \(1/2\)) and define the finite-box twisted partition sum \(Z_{\pm, L}(\theta)\) (which is strictly positive in a neighborhood of \(\theta = 0\) whenever the closed sum is positive and summable) and dimensionless helicity moduli
\begin{equation}\label{eq:sf-stiff}
  \beta \Upsilon_{\pm, L}
  = L^{2 - d} \left.\frac{\dd^2}{\dd\theta^2}\bigl[-\log Z_{\pm, L}(\theta)\bigr]\right\vert_{\theta = 0}
  = L^{2 - d} \langle W_\pm^2 \rangle.
\end{equation}

\subsection{Thermal phase separation in two and three dimensions}\label{subsec:sf-main}

\begin{theorem}[Fixed-Hamiltonian pair superfluidity]\label{thm:pair-superfluid}
There exist a microscopic single-well parameter set \(m_0\) (with cap \(\nu_0 \ge 2\), positive relaxed repulsion \(U_* > 0\), \(0 < \omega_c \le 1/2\), and zero bare pair hopping), common inverse-temperature thresholds \(0 < T_0 < 1 < B\), and constants
\begin{equation}\label{eq:sf-constants}
  a > \frac{499}{1000},
  \qquad
  0 < \eta < \frac{1}{2048},
  \qquad
  r > 0,
  \qquad
  b_0 > \frac{133}{100},
  \qquad
  C_1 > 0,
\end{equation}
with \(h(\nu) / \omega_c \to 0\) as \(\nu \to \infty\) (holding \(h \nu = 4 J b^4\) constant), such that for \emph{every} finite cap \(\nu \ge \nu_0\) and \emph{every} strictly positive relaxed repulsion \(\Uad\) satisfying \(0 < \Uad \nu^2 \le U_* \nu_0^2\), the fixed Hamiltonian \(H(\nu, \Uad)\) obeys the microscopic single-well and retarded-window conditions (\(\Ubare = \Uad - 4\alpha_- \omega_c < 0 < \Uad\)) together with both temperature regimes below across all tori \(L \ge 4\) and all coordinate axes in \(d = 2\) and \(d = 3\):
\begin{enumerate}
  \item \emph{Low-temperature pair-superfluid window (\(\beta \in [1, B]\)).} The continuous-time expansion has nonnegative terms and a strictly positive, summable closed partition sum with exact oscillator-mode realization and genuine Peierls differentiability (with \(Z_{\pm, L}(\theta) > 0\) near \(\theta = 0\)) verifying~\eqref{eq:sf-stiff} at every \(L \ge 4\); moreover, setting \(P_L^{(d)} = L^d 2^{-(L - 1)}\):
  \begin{itemize}
    \item \emph{Three-dimensional pair ODLRO (\(d = 3\)):} for all distinct \(x \ne y\),
    \begin{equation}\label{eq:sf-3d}
      G_2(x, y) \ge \frac{1}{2},
      \qquad
      \overline{G}_2(x) \ge \frac{L^3 - 1}{2 L^3}.
    \end{equation}
    \item \emph{Two-dimensional algebraic pair order (\(d = 2\)):} for all distinct \(x \ne y\),
    \begin{equation}\label{eq:sf-2d}
      a\bigl(1 + R(y - x)\bigr)^{-\eta}
      \le G_2(x, y)
      \le \bigl(1 + R(y - x)\bigr)^{-r},
    \end{equation}
    the off-diagonal row sum diverges at least as \(S_2(x) \ge (L^2 - 1)\,a L^{-\eta} \to \infty\), and along every basepoint sequence \(x_L \in \Lambda_L^{(2)}\) the off-diagonal volume average vanishes (\(\overline{G}_2(x_L) \to 0\) as \(L \to \infty\)).
    \item \emph{Single-particle exponential decay and stiffness separation (\(d \in \{2, 3\}\)):} for all \(x \ne y\), all \(\sigma \in \{\uparrow, \downarrow\}\), and every coordinate axis,
    \begin{gather}
      0 \le G_{1,\sigma}(x, y) \le 2^{-D_1(x, y)}, \label{eq:sf-single}\\
      b_0 \le \beta \Upsilon_{+, L} \le C_1, \qquad
      \Prob(W_- \ne 0) \le P_L^{(d)}, \qquad
      0 \le \beta \Upsilon_{-, L} \le C_1 \min\bigl(1, \sqrt{P_L^{(d)}}\bigr), \label{eq:sf-stiff-bounds}
    \end{gather}
    so \(\beta \Upsilon_{-, L} \to 0\) as \(L \to \infty\) along arbitrary sequences of coordinate axes.
  \end{itemize}
  \item \emph{High-temperature exponential disorder (\(\beta \in (0, T_0]\)).} For the \emph{same} fixed Hamiltonian \(H(\nu, \Uad)\), both specified correlation functions and both stiffnesses decay exponentially: for all \(x, y \in \Lambda_L^{(d)}\) (giving exponential off-diagonal decay for \(x \ne y\), and trivially holding for the coincident-site insertion convention \(G_2(x, x) = G_{1,\sigma}(x, x) = 1 \le 4\)),
  \begin{equation}\label{eq:sf-hot}
    0 \le G_2(x, y),\ G_{1,\sigma}(x, y) \le 4 \cdot 2^{-D_1(x, y)},
    \qquad
    S_2^{(2\mathrm{D})}(x) \le 36,
    \qquad
    S_2^{(3\mathrm{D})}(x) \le 108,
  \end{equation}
  both Peierls twist channels satisfy~\eqref{eq:sf-stiff} with \(0 \le \beta \Upsilon_{\pm, L} \le 2 L^{2 + 2d} 2^{-(L - 1)}\), and \(\beta \Upsilon_{\pm, L} \to 0\) as \(L \to \infty\) at fixed \(\beta \in (0, T_0]\) along arbitrary axis sequences.
\end{enumerate}
\end{theorem}

The high-temperature phase in part~(2) follows from an explicit, cap-independent sufficient criterion valid for any single-well parameter set satisfying~\eqref{eq:sf-params}.

\begin{theorem}[Explicit sufficient condition for high-temperature disorder]\label{thm:high-temp}
Let \(m\) be any valid single-well parameter set (\(\nu \ge 2\), \(\gamma > 0\), \(0 < \Uad \nu^2 < \gamma\), \(J > 0\), \(0 < \omega_c \le 1/2\), \(C > 0\)), and let \(\beta \in (0, 1]\) satisfy
\begin{equation}\label{eq:sf-hot-cond}
  3 \beta \gamma \le 1
  \qquad \text{and} \qquad
  \beta h \nu \le 2^{-57}.
\end{equation}
Then the thermal expansion at inverse temperature \(\beta\) obeys the exact unscaled oscillator realization and all high-temperature bounds in~\eqref{eq:sf-hot} and \(\beta \Upsilon_{\pm, L} \le 2 L^{2 + 2d} 2^{-(L - 1)} \to 0\) in both \(d = 2\) and \(d = 3\).
\end{theorem}

Because \(\gamma\) and \(h \nu = 4 J b^4\) stay fixed across the cap family \(\nu \ge \nu_0\), condition~\eqref{eq:sf-hot-cond} supplies a single uniform threshold \(T_0 \in (0, 1)\) working for every \((\nu, \Uad)\) in Theorem~\ref{thm:pair-superfluid}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.10,0.95) rectangle (8.60,5.95);

  \fill[hotfill] (1.10,0.95) rectangle (2.75,5.95);

  \fill[coldfill] (5.45,0.95) rectangle (8.05,5.95);

  \fill[coldink!20] (5.45,2.15) rectangle (8.05,3.70);

  \draw[hotink,line width=0.95pt] (2.75,0.95) -- (2.75,5.95);
  \draw[coldink,line width=0.95pt] (5.45,0.95) -- (5.45,5.95);
  \draw[coldink,line width=0.95pt] (8.05,0.95) -- (8.05,5.95);

  \draw[coldink,line width=1.25pt] (5.45,2.15) -- (8.05,2.15);
  \draw[coldink,densely dashed,line width=0.95pt] (5.45,3.70) -- (8.05,3.70);
  \node[anchor=center,font=\fontsize{6.3pt}{7.3pt}\selectfont,text=coldink,align=center] at (6.75,2.93)
    {Certified band\\[-1pt]\(b_0 \le \beta\Upsilon_{+,L} \le C_1\)};
  \node[anchor=north east,font=\fontsize{6.1pt}{7.1pt}\selectfont,text=coldink] at (7.98,2.10)
    {\(b_0 > 1.33\)};
  \node[anchor=south east,font=\fontsize{6.1pt}{7.1pt}\selectfont,text=coldink] at (7.98,3.74)
    {\(C_1\)};

  \draw[coldink,line width=1.45pt] (1.10,0.98) -- (2.75,0.98);
  \draw[accentred,dash dot,line width=1.2pt] (1.10,1.08) -- (2.75,1.08);
  \draw[hotink,fill=white,line width=0.85pt] (1.13,0.98) circle (1.7pt);
  \fill[hotink] (2.75,0.98) circle (1.9pt);

  \draw[accentred,dash dot,line width=1.3pt] (5.45,0.99) -- (8.05,0.99);
  \fill[accentred] (5.45,0.99) circle (1.9pt);
  \fill[accentred] (8.05,0.99) circle (1.9pt);

  \node[anchor=north,font=\fontsize{6.4pt}{7.6pt}\selectfont\bfseries,text=hotink,align=center] at (1.92,5.32)
    {Disordered\\[-1pt]\(\beta \in (0, T_0]\)};
  \node[anchor=north,font=\fontsize{6.0pt}{7.2pt}\selectfont,text=hotink,align=center] at (1.92,4.42)
    {\(G_2,\,G_{1,\sigma}\)\\[-1pt]\(\le 4{\cdot}2^{-D_1}\)\\[-1pt]\(\Upsilon_\pm \to 0\)};

  \node[anchor=north,font=\fontsize{6.5pt}{7.6pt}\selectfont\bfseries,text=coldink,align=center] at (6.75,5.80)
    {Pair Superfluid\\[-1pt]\(\beta \in [1, B]\)};
  \node[anchor=north,font=\fontsize{6.1pt}{7.3pt}\selectfont,text=coldink,align=center] at (6.75,5.02)
    {3D: \(G_2 \ge \tfrac{1}{2}\)\\[-1pt]2D: algebraic \(G_2\)};

  \fill[coldink!20,draw=coldink,line width=0.55pt] (2.88,5.33) rectangle (3.24,5.51);
  \node[anchor=west,font=\fontsize{6.1pt}{7.1pt}\selectfont] at (3.30,5.42) {\(\beta\Upsilon_{+,L} \in [b_0, C_1]\)};

  \draw[accentred,dash dot,line width=1.25pt] (2.88,4.88) -- (3.24,4.88);
  \fill[accentred] (3.06,4.88) circle (1.5pt);
  \node[anchor=west,font=\fontsize{6.1pt}{7.1pt}\selectfont] at (3.30,4.88) {\(\beta\Upsilon_{-,L} \to 0\)};

  \draw[coldink,line width=1.3pt] (2.88,4.36) -- (3.24,4.36);
  \node[anchor=west,font=\fontsize{6.1pt}{7.1pt}\selectfont] at (3.30,4.36) {Hot \(\Upsilon_{\pm,L} \to 0\)};

  \node[anchor=north,font=\fontsize{6.2pt}{7.3pt}\selectfont,text=subgray,align=center] at (4.10,2.78)
    {Single-particle\\[-1pt]\(G_{1,\sigma} \le 2^{-D_1}\)\\[-1pt]on \([1, B]\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.20,5.88) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.10,0.95) rectangle (8.60,5.95);

\foreach \tx in {1.10, 2.75, 5.45, 8.05, 8.60} {
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.95) -- (\tx,5.82);
}
\foreach \tx in {1.92, 4.10, 6.75, 8.32} {
  \draw[black,line width=0.45pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.45pt] (\tx,5.95) -- (\tx,5.88);
}
\node[below=2pt,font=\scriptsize] at (1.10,0.95) {\(0\)};
\node[below=2pt,font=\scriptsize,text=hotink] at (2.75,0.95) {\(T_0\)};
\node[below=2pt,font=\scriptsize,text=coldink] at (5.45,0.95) {\(1\)};
\node[below=2pt,font=\scriptsize,text=coldink] at (8.05,0.95) {\(B\)};
\node[font=\footnotesize] at (4.85,0.22) {Inverse temperature \(\beta\) (fixed \(H(\nu, \Uad)\), not to scale)};

\foreach \ty in {0.95, 2.15, 3.70, 5.25} {
  \draw[black,line width=0.6pt] (1.10,\ty) -- (1.23,\ty);
  \draw[black,line width=0.6pt] (8.60,\ty) -- (8.47,\ty);
}
\foreach \ty in {1.55, 2.92, 4.48} {
  \draw[black,line width=0.45pt] (1.10,\ty) -- (1.17,\ty);
  \draw[black,line width=0.45pt] (8.60,\ty) -- (8.53,\ty);
}
\node[left=2pt,font=\scriptsize] at (1.10,0.95) {\(0\)};
\node[left=2pt,font=\scriptsize,text=coldink] at (1.10,2.15) {\(b_0\)};
\node[left=2pt,font=\scriptsize,text=coldink] at (1.10,3.70) {\(C_1\)};
\node[rotate=90,font=\footnotesize] at (0.34,3.45) {Dimensionless stiffness \(\beta\Upsilon_{\pm,L}\)};

\node[anchor=north west,font=\footnotesize\bfseries] at (8.88,5.96) {(b)};

\begin{scope}[shift={(9.62,3.62)}]
  \node[anchor=west,font=\fontsize{6.8pt}{7.8pt}\selectfont\bfseries,text=coldink] at (-0.08,2.14)
    {Common twist \((\theta, \theta)\): pair winding};
  \foreach \ix in {0,1,2,3,4} {
    \draw[subgray!38,line width=0.5pt] (\ix*0.72,0.18) -- (\ix*0.72,1.50);
  }
  \foreach \iy in {0,1,2} {
    \draw[subgray!38,line width=0.5pt] (0,0.18+\iy*0.66) -- (2.88,0.18+\iy*0.66);
  }
  \draw[coldink,densely dashed,line width=0.95pt] (1.80,0.08) -- (1.80,1.62);
  \node[anchor=west,font=\fontsize{6.1pt}{7.0pt}\selectfont,text=coldink] at (1.84,1.72) {twist cut};
  \draw[coldink,->,line width=1.25pt] (0.0,0.90) -- (2.88,0.90);
  \draw[disink,->,densely dashed,line width=1.05pt] (0.0,0.78) -- (2.88,0.78);
  \foreach \ix in {0,1,2,3,4} {
    \fill[coldfill,draw=coldink,line width=0.55pt] (\ix*0.72,0.84) circle (2.2pt);
  }
  \node[anchor=west,font=\fontsize{6.3pt}{7.3pt}\selectfont,text=coldink,align=left] at (-0.06,-0.16)
    {Co-moving pairs (\(W_+ = 2W\)): \(\beta\Upsilon_{+,L} > 1.33\)};
\end{scope}

\begin{scope}[shift={(9.62,0.72)}]
  \node[anchor=west,font=\fontsize{6.8pt}{7.8pt}\selectfont\bfseries,text=hotink] at (-0.08,2.10)
    {Relative twist \((\theta, -\theta)\): suppressed};
  \foreach \ix in {0,1,2,3,4} {
    \draw[subgray!38,line width=0.5pt] (\ix*0.72,0.34) -- (\ix*0.72,1.66);
  }
  \foreach \iy in {0,1,2} {
    \draw[subgray!38,line width=0.5pt] (0,0.34+\iy*0.66) -- (2.88,0.34+\iy*0.66);
  }
  \draw[hotink,densely dashed,line width=0.95pt] (1.80,0.24) -- (1.80,1.78);
  \draw[accentred,->,line width=1.2pt] (0.0,1.00) -- (0.72,1.00) -- (0.72,1.66) -- (2.16,1.66) -- (2.16,1.00) -- (2.88,1.00);
  \foreach \px/\py in {0/1.00, 0.72/1.00, 0.72/1.66, 1.44/1.66, 2.16/1.66, 2.16/1.00, 2.88/1.00} {
    \fill[hotfill,draw=accentred,line width=0.7pt] (\px,\py) circle (2.5pt);
  }
  \node[anchor=west,font=\fontsize{6.3pt}{7.3pt}\selectfont,text=hotink,align=left] at (-0.06,-0.08)
    {Spanning defect path (\(W_- \ne 0\)):\\[-1pt]\(\Pr(W_- \ne 0) \le L^d 2^{-(L-1)}\), \(\beta\Upsilon_{-,L} \to 0\)};
\end{scope}
\end{tikzpicture}
\caption{Grand canonical single-well thermal phase diagram and stiffness separation for a fixed Hamiltonian \(H(\nu, \Uad)\) with \(\Uad > 0\) and zero bare pair hopping (Theorems~\ref{thm:pair-superfluid} and~\ref{thm:high-temp}).
\textbf{(a)} Certified high-temperature disordered phase \(\beta \in (0, T_0]\) (pale red; open at \(0\), closed at \(T_0\)) where both specified correlations decay as \(\le 4 \cdot 2^{-D_1}\) and both stiffnesses vanish as \(L \to \infty\), and certified low-temperature pair-superfluid window \(\beta \in [1, B]\) (pale blue; closed at \(1\) and \(B\)) exhibiting 3D pair ODLRO, 2D algebraic pair order, exponential single-particle decay, finite-volume common stiffness confined to the certified band \(b_0 \le \beta\Upsilon_{+,L} \le C_1\) with \(b_0 > 133/100\) (both axes schematic, not to scale; no monotonicity or thermodynamic limit curve is claimed), and vanishing counterflow stiffness \(\beta\Upsilon_{-,L} \to 0\). Uncertified temperature intervals \((T_0, 1)\) and \((B, \infty)\) remain white.
\textbf{(b)} Physical origin of stiffness separation: common-mode twists couple to charge-\(2\) neutral pair currents across the periodic twist cut (co-moving equal windings \(W_\uparrow = W_\downarrow = W\) contribute \(W_+ = 2W\)), whereas any nonzero relative winding \(W_- \ne 0\) forces a spanning self-avoiding path of at least \(L - 1\) exceptional sites suppressed exponentially in \(L\) (separately, a single-particle insertion at \(x, y\) forces an exceptional path controlled by \(D_1(x, y)\)).}
\label{fig:superfluid-phase}
\end{figure}

\subsection{Structure of the grand canonical proof}\label{subsec:sf-proof}

The proof of Theorems~\ref{thm:pair-superfluid} and~\ref{thm:high-temp} overcomes two structural obstacles: (i) adjacent sites share the same nearest-neighbor edge jump processes, preventing naive single-site factorization, and (ii) the microscopic model contains no bare pair hopping, so pair mobility must emerge from correlated two-hop single-particle processes without truncating higher-order multi-hop diagrams.

\paragraph{1. Neutral two-hop processes on shared edges.}
Discretizing the unit thermal circle into \(b^2\) coarse blocks of refined imaginary-time subintervals, we separate local edge histories into empty blocks and charge-neutral two-hop events (either a same-species return or a pair translation in either time ordering) versus exceptional events (including non-neutral blocks, blocks containing at least three jumps, and excessive local jump counts). Because each edge jump process is read only by its two incident vertices, packing disjoint closed stars on lattices of degree at most \(6\) and integrating the edge variables unique to each block before applying Cauchy--Schwarz isolates the neutral two-hop pair weights while retaining all correlations across shared edges.

\paragraph{2. Odd-mesh Fourier comparison.}
On odd angular meshes \(\Z/q\Z\), positive Fourier weights establish an annealed Ginibre-type comparison~\cite{ginibre1970,gallavotti1971} giving lower bounds on microscopic pair correlations and normalized twist deficits \(1 - Z(\theta)/Z(0)\) (equivalently upper bounds on \(Z(\theta)/Z(0)\)) in terms of a reference integer-current ensemble with a wrapped Bessel-based edge weight carrying an additional zero-current contribution. At fixed finite volume \(L\), for each sufficiently fine fixed odd angular mesh \(\Z/q\Z\) we first pass to the continuous-time limit (with a correspondingly fine time mesh) and then send \(q \to \infty\), converting modular current conservation into exact integer conservation in continuous time before any volume limit is taken.

\paragraph{3. Pair correlations in two and three dimensions.}
In three dimensions, a cubic-lattice current comparison proves the uniform ODLRO floor \(G_2(x, y) \ge 1/2\) for all \(x \ne y\) and all \(L \ge 4\) (compare the infrared-bound approach to long-range order in classical and quantum spin systems~\cite{dls1978,fss1976}). In two dimensions, comparison by translations of integer currents yields the algebraic lower bound \(G_2(x, y) \ge a (1 + R)^{-\eta}\) with \(a > 499/1000\) and \(0 < \eta < 1/2048\) (in the spirit of Fr\"ohlich--Spencer~\cite{fs1981}), while a complex-rotation logarithmic Dirichlet bound~\cite{mcbryan1977,komatasaki1992,bfu2017} supplies the algebraic upper bound \(G_2(x, y) \le (1 + R)^{-r}\) (\(r > 0\)). Because \(0 < \eta < 1\) and \(r > 0\), the off-diagonal row sum diverges at least as \((L^2 - 1) a L^{-\eta} \to \infty\) while its volume average tends to zero, establishing algebraic pair order with a vanishing off-diagonal volume average~\cite{mermin1966,hohenberg1967,berezinskii1972,kt1973}.

\paragraph{4. Common-mode stiffness versus counterflow suppression.}
Under the common twist \((\theta, \theta)\), each pair crossing of the periodic seam contributes twice its signed winding. In \(d = 2\) a single torus plane, and in \(d = 3\) a disjoint stack of \(L\) parallel two-dimensional planes orthogonal to the twisted seam (supplying the factor \(L\) needed to cancel \(L^{2 - d} = L^{-1}\)), prove the uniform common-stiffness lower bound \(\beta \Upsilon_{+, L} \ge b_0 > 133/100\) across all axes. Conversely, a single-particle insertion at \(x, y\) forces a path of exceptional sites controlled by the distance \(D_1(x, y)\), whereas any nonzero counterflow winding \(W_- \ne 0\) forces a spanning self-avoiding path of at least \(L - 1\) exceptional sites forced by the relative-current constraint; under an auxiliary projected distribution of site labels, the conditional odds of an exceptional site are at most \(1/14\), and combining this bound with at most \(7\) continuation choices per step and the comparison to microscopic events yields \(G_{1,\sigma}(x, y) \le 2^{-D_1(x, y)}\) and \(\Pr(W_- \ne 0) \le P_L^{(d)} = L^d 2^{-(L - 1)}\). Controlling the fourth moment of \(L W_- / L^{d/2}\) via a uniform exponential moment bound and applying Cauchy--Schwarz against \(\mathbf{1}_{W_- \ne 0}\) produces the quantitative decay \(\beta \Upsilon_{-, L} \le C_1 \sqrt{P_L^{(d)}} \to 0\).

\paragraph{5. Extension to uniform temperature windows.}
To extend the low-temperature estimates from \(\beta = 1\) to a common interval \([1, B]\) (\(B > 1\)), we first introduce strict margins in the quantitative comparison conditions by halving the reference cutoff \(\omega_c\) and contact repulsion \(U\), and then combine one-sided continuity and monotonicity in \(\beta\); scaling \(\nu \ge \nu_0\) with \(h \nu\) constant and \(0 < \Uad \nu^2 \le U_* \nu_0^2\) preserves the upper and lower bounds on local occupation weights and bath inequalities simultaneously. Finally, under~\eqref{eq:sf-hot-cond} at high temperature, every active site pays a local factor \(2^{-16}\) bounded using the jump counts on incident edges (requiring no cluster-expansion animal enumeration), yielding exponential decay of both \(G_2\) and \(G_{1,\sigma}\) and vanishing of both stiffnesses via single-vertex exponential tilts.

\section{Discussion}\label{sec:discussion}

\subsection{Retarded on-site pairing against static repulsion}\label{subsec:disc-physics}

A static on-site criterion does not, in general, determine bipolaron binding: in the Holstein--Hubbard model, mobile intersite bipolarons can survive even when the effective static on-site interaction is repulsive~\cite{bonca2000,macridin2004}. The mechanism studied here involves opposite couplings of two bosonic species to independent local Ohmic reservoirs through the \emph{difference density} \(s_x = n_{x\uparrow} - n_{x\downarrow}\) rather than the total density, yielding asymptotically unit \emph{on-site} pair contact in the two-particle scaling regime \(p > 1\) and \(0 < u < 2z\) despite a strictly positive bath-relaxed contact cost \(\Uad > 0\), together with uniform finite-graph drag and positive-temperature pair order in two and three dimensions. The decisive quantity is the separation between the instantaneous bare coefficient \(\Ubare = \Uad - 2c\) and the relaxed static contact energy \(\Uad\):
\begin{itemize}
  \item When \(\Ubare \ge 0\) (\(\Uad \ge 2c\)), positive binding is excluded under both the spectral criterion \(\Delta(u) \le 0\) (Theorem~\ref{thm:reflection}, for real symmetric hopping \(-t J\) with \(t \ge 0\), nonnegative off-diagonal \(J_{ij}\), and almost-everywhere disjoint nonnegative sources with \(2\norm{r_i}_2^2 \le u\)) and the thermal partition criterion \(Z_2(N, P; u) \le Z_1(N) Z_1(P)\) (Theorem~\ref{thm:thermal-binding}, when \(u \ge 2\rho_j(\R)\) at each site and \(t(e) \ge 0\)).
  \item When \(\Ubare < 0 < \Uad\), static double occupancy carries a positive static interspecies contact cost \(\Uad > 0\), yet individual hops break local neutrality \(s_x = 0\) and incur a high-frequency bath cost on scale \(\omega_c\). Co-tunneling of an \(\uparrow\downarrow\) pair via two successive single-particle hops avoids permanent bath displacement and lowers the leading kinetic energy by \(2z A\) relative to two separated particles. Within this retarded window, our theorems establish four distinct results in separately specified regimes: two-particle binding across \(0 < u = \Uad / A < 2z\) for fixed \(p > 1\) as \(t/\omega_c \downarrow 0\) (Theorem~\ref{thm:two-particle}), finite-density canonical hard-core pairing and unit saturation below \(\sqrt{10} - 3\) for sufficiently accurate near-ground states at balanced fillings on even tori \(L \ge 4\) as \(t/\omega_c \downarrow 0\) (Theorem~\ref{thm:canonical-contact}, alongside vanishing on-site pair fraction above \(u = 8\) for \(1 \le k \le L^2/2\)), finite-volume persistence of strictly positive superfluid drag into \(\Uad > 0\) whenever every site has nonzero bath coupling and a nonzero winding is reachable (Theorem~\ref{thm:drag}), and a specific single-well parameter family realizing macroscopic pair superfluidity in two and three dimensions (Theorem~\ref{thm:pair-superfluid}).
\end{itemize}

Equally illuminating is the sharp contrast with the \emph{common-bath} channel (\(n_{x\uparrow} + n_{x\downarrow}\)). Whereas a difference-density bath with symmetric real hopping, antisymmetric cut increments, and a nonempty particle-number sector (\(N \le M\abs{V}\)) gives nonnegative superfluid drag \(\Upsilon_{\uparrow\downarrow} \ge 0\) for \(\Uad \le 0\) (strictly positive when every site has nonzero bath coupling and a nonzero winding is reachable), a common bath at species-wise hard-core half filling (\(M = 1\), \(\abs{V} = 2N\)) with matched complementary potentials and \(\Uad \ge 0\) maps by exact particle--hole conjugation (Theorem~\ref{thm:counterwinding}) onto a differential bath at \(-\Uad\); consequently, the common-bath drag equals the negative of the differential-bath drag at \(-\Uad\) and is nonpositive (\(\Upsilon_{\uparrow\downarrow} \le 0\), strictly negative under the same sitewise bath-coupling and nonzero-winding hypotheses) on \emph{any} finite graph, including frustrated non-bipartite lattices. Under this particle--hole correspondence, the two bath channels have opposite finite-volume drag signs at matched complementary potentials and opposite relaxed contact coefficients (\(u\) versus \(-u\); compare paired versus counterflow regimes~\cite{kuklov2003,kuklov2004,kuklov2004psf,sellin2018}).

\subsection{Experimental platforms}\label{subsec:disc-exp}

Two experimental platforms provide possible starting points for engineering a difference-density Ohmic environment:

\paragraph{Two-species ultracold bosons coupled to a gapless atomic reservoir.}
Atomic quantum dots in one-dimensional bosonic reservoirs can realize Ohmic spin--boson physics~\cite{recati2005}, and related optical-lattice platforms~\cite{bloch2008} couple lattice impurities to a superfluid Bose--Einstein condensate~\cite{bruderer2007} or a degenerate Fermi sea~\cite{knap2013}. In optical-lattice mixtures of two bosonic hyperfine states (or two atomic species) immersed in such an atomic reservoir, tuning the interspecies scattering lengths so that the reservoir interacts oppositely with the two lattice species (\(g_{\uparrow, R} = -g_{\downarrow, R}\)) could realize a local bath coupled directly to the spin/difference density \(n_{x\uparrow} - n_{x\downarrow}\), provided that independent site-local reservoirs, an exponential Ohmic spectrum with cutoff \(\omega_c\), effective finite occupation bounds, and the required parameter hierarchy are achieved. If this microscopic equilibrium model and its parameter hierarchy are realized, the predicted pair correlations (long-range in 3D and algebraic in 2D, accompanied by exponential suppression of single-species coherence even while static adiabatic interactions remain repulsive, \(\Uad > 0\)) could provide experimental signatures of the phase; moreover, the stiffness bounds imply positive interspecies drag \(\beta\Upsilon_{\uparrow\downarrow, L} = (\beta\Upsilon_{+, L} - \beta\Upsilon_{-, L})/4 \ge (b_0 - C_1 \sqrt{P_L^{(d)}})/4 > 0\) for sufficiently large systems in the low-temperature window.

\paragraph{Dissipative Josephson-junction arrays.}
Tunable dissipative environments have been studied extensively in two-dimensional Josephson-junction arrays coupled to a nearby two-dimensional electron gas~\cite{rimberg1997}, amorphous superconducting thin films near a metallic ground plane~\cite{mason2002}, and microscopic oscillator-bath models of resistively shunted junctions~\cite{chakravarty1988}. In capacitively coupled ground-plane architectures, however, the dissipative spectrum can acquire a low-frequency cutoff~\cite{wagenblast1997}, so realizing the infrared Ohmic response in the relative-density channel would require additional circuit engineering. In two-layer superconducting Josephson-junction arrays, Ohmic shunts acting on the relative charge (voltage difference) between two superconducting layers could couple directly to the difference density \(n_{x\uparrow} - n_{x\downarrow}\) without directly shunting the symmetric charge mode, provided that independent site-local Ohmic shunts, finite local charging-level truncation, negligible symmetric-mode dissipation (an additional physical assumption outside our equilibrium model), and the required parameter hierarchy are achieved. Within that equilibrium description, Theorem~\ref{thm:pair-superfluid} provides a rigorous lattice realization of a finite-temperature composite-pair superconducting phase in which single-layer phase coherence decays exponentially (\(G_{1,\sigma} \le 2^{-D_1}\)) and the antisymmetric interlayer stiffness vanishes (\(\Upsilon_- \to 0\)), while symmetric co-moving pair currents retain a uniformly positive static stiffness (\(\beta \Upsilon_+ > 133/100\)).

\subsection{Open problems}\label{subsec:disc-open}

Several sharp mathematical problems remain open beyond the scope of the present theorems:
\begin{enumerate}
  \item \emph{Critical temperature and universal BKT behavior in \(d = 2\).} Theorem~\ref{thm:pair-superfluid} proves the existence of a high-temperature disordered interval \((0, T_0]\) and a low-temperature pair-superfluid interval \([1, B]\) for the same fixed Hamiltonian, with two-dimensional algebraic bounds \(a(1 + R)^{-\eta} \le G_2 \le (1 + R)^{-r}\) and \(\beta \Upsilon_{+, L} \ge b_0 > 133/100\). Locating the transition temperature, proving monotonicity in \(\beta\), showing equality of the upper and lower decay exponents, and establishing the universal Nelson--Kosterlitz stiffness jump~\cite{nk1977} (here rescaled by the pair charge \(2\); the corresponding anomalous helicity-modulus jump associated with half-vortex unbinding has been investigated numerically in constrained pair superfluids~\cite{bonnes2012}) remain open.
  \item \emph{Finite-hopping superfluidity versus phase separation in the canonical hard-core model.} Theorems~\ref{thm:canonical-energy} and~\ref{thm:canonical-contact} prove volume- and density-uniform energy convergence and unit pair saturation for sufficiently accurate near-ground states at balanced fillings on even tori \(L \ge 4\) in \(0 \le u < \sqrt{10} - 3\) as \(t/\omega_c \downarrow 0\) in the species-wise hard-core model, where the fully paired block of the effective model describes hard-core composite pairs with residual interactions. Determining whether the canonical hard-core ground state exhibits off-diagonal pair superfluidity or phase separation at fixed finite hopping, and identifying the sharp saturation boundary beyond \(\sqrt{10} - 3\), remain open.
  \item \emph{Subleading binding above \(u = 2z\) and infinite-cap limit.} Theorem~\ref{thm:two-particle} establishes \(\Delta(u A)/A \to 0\) and vanishing pair contact for sufficiently accurate near-ground states as \(t/\omega_c \downarrow 0\) when \(u > 2z\), without resolving the sign of any \(o(A)\) subleading binding energy in that regime. Likewise, every member of the grand canonical family in Theorem~\ref{thm:pair-superfluid} has a finite occupation cap \(\nu\); although \(h(\nu)/\omega_c \to 0\) along the family, the well center \((\nu - 1, \nu - 1)\) grows with \(\nu\) and the allowed upper bound on \(\Uad\) scales as \(\nu^{-2}\). Proving pair superfluidity with a fixed cap-independent \(\Uad > 0\) in an untruncated soft-core Bose--Hubbard model remains an inviting challenge.
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

All twenty-eight public theorems underlying Theorems~\ref{thm:oscillator}--\ref{thm:high-temp} have been formally proved from first principles in Lean~4.36.0~\cite{lean4} with Mathlib~v4.36.0~\cite{mathlib} (Lean commit \code{611c117b}, Mathlib commit \code{fc4f59e5}) in the standalone Apache-2.0 repository \code{ohmic-pair-superfluid-lean} (Lake package \code{ohmic_pair_superfluid}, revision \code{c7e70d6}, publicly available at \url{https://github.com/takkyu2/ohmic-pair-superfluid-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25696037}). No theorem from the mathematical-physics literature is assumed as an axiom, and no floating-point simulation, random sampling, or external solver verdict enters any proof. All twenty-eight comparison targets depend exclusively on Lean's three standard axioms: \code{propext}, \code{Classical.choice}, and \code{Quot.sound}.

\subsection{Theorem concordance}\label{subsec:app-concordance}

The standalone package contains 645 tracked files totaling 2,389,424 bytes (2.28~MiB), including 615 Lean source files (57,098 physical lines): \code{Challenge.lean}, \code{Solution.lean}, \code{Axioms.lean}, \code{scripts/Interface.lean}, 63 verbatim \code{QXY/} modules (reused from the companion Apache-2.0 library \code{quantum-bkt-lean}~\cite{misaki2026bkt} for the two-dimensional integer-current translation engine, importing no quantum XY phase-transition theorem), and 548 \code{Ohmic/} modules (with \code{Ohmic/Cycle.lean} adapted from four cyclic-chain modules of \code{quantum-bkt-lean} to an arbitrary commutative semiring and all remaining 547 modules newly developed). Every Lean source file begins with \code{module} and stays well below the 10,000-line per-file cap.

The independent specification \code{Challenge.lean} (999 physical lines, 60,251 bytes) imports only \code{Mathlib}, defines all three microscopic models cleanly across 500 sorry-free kernel declarations (86 theorems and 381 definitions), and states the twenty-eight targets in namespace \code{Ohmic.Results} using one \code{by sorry} placeholder per comparison target. The proof entry point \code{Solution.lean} (417 lines) never imports \code{Challenge.lean}, proves all twenty-eight targets with zero \code{sorry} placeholders across 612 solution modules, and uses no \code{native_decide} or unsafe primitives. Tables~\ref{tab:concordance-a} and~\ref{tab:concordance-b} map all twenty-eight targets in \code{comparator.json} order to the theorems of Sections~\ref{sec:models}--\ref{sec:superfluid}.

\begin{table}[htbp]
\centering\footnotesize
\caption{Concordance between the comparison targets in \code{Challenge.lean} and \code{Solution.lean} (Part~I: targets 1--14 in \code{comparator.json} order, namespace \code{Ohmic.Results}) and the theorems of this paper.}
\label{tab:concordance-a}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{3.45cm}>{\raggedright\arraybackslash}p{2.75cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean target (\code{Ohmic.Results.*}) & Paper result & Statement summary \\
\midrule
1 & \code{oscillator} & Thm.~\ref{thm:oscillator}(1) & Existence, uniqueness, diagonal trace, and nuclear summability of driven oscillator evolution \\
2 & \code{continuum} & Thm.~\ref{thm:oscillator}(2) & Positive-frequency support of \code{Bath.ohmic}, \code{logRatio} integrability, exact continuum action (mass \(2\alpha\omega_c\) via \code{Bath.ohmic_mass}) \\
3 & \code{oscillator_weight} & Thm.~\ref{thm:oscillator}(3) & Sitewise oscillator realization of differential and common worldline influence functionals \\
4 & \code{paths_criterion} & Thm.~\ref{thm:reachability} & Clock-free combinatorial characterization of \code{reachable} and \code{moving}; symmetric filling criterion \\
5 & \code{differential} & Thm.~\ref{thm:gram-diff} & Differential-bath PSD principal sections (\(\Uad \le 0\), signed \(t\)) and PD equivalence when \(\rho_j(\R) > 0\) everywhere \\
6 & \code{twisted_trace} & Thm.~\ref{thm:all-twists}(1) & Symmetric \(t\), antisymmetric \(a\): finite \((2,2)\) winding moments and complex Fourier equality with cosine sum \(Z_K(\theta,\varphi)\) \\
7 & \code{all_twists} & Thm.~\ref{thm:all-twists}(2) & Symmetric \(t\), antisymmetric \(a\), \(N \le M\abs{V}\), \(\beta > 0\): log-derivative, \(Z_K(\theta,\varphi) > 0\), static floor \\
8 & \code{winding_response} & Thm.~\ref{thm:drag}(1) & \(u \le 0\), sym.\ \(t\), antisym.\ \(a\), \(N \le M\abs{V}\): free-energy/CS bounds, nonnegative drag (strict if \(\rho_j(\R) > 0\) everywhere and a nonzero winding is reachable) \\
9 & \code{small_repulsion} & Thm.~\ref{thm:drag}(2) & \(\rho_j(\R) > 0\) everywhere and a reachable nonzero winding (no symmetry needed): persistence of \(Z_K(0,0) > 0\) and strict positive drag to \(u \in (0, u_*)\) \\
10 & \code{counterwinding} & Thm.~\ref{thm:counterwinding} & \(u \ge 0\), half filling (\(M=1\), \(\abs{V}=2N\), sym.\ \(t\), antisym.\ \(a\), \(W(\bar m)=W(m)\)): drag \(=-\Upsilon_{\mathrm{diff}}(-u) \le 0\) (strict if \(\rho_j(\R) > 0\) everywhere with nonzero winding) \\
11 & \code{matched} & Thm.~\ref{thm:counterwinding} & Generalization to \(u \ge 0\) and matched complementary potentials \(W(\bar m) = U(m) + c_0\) under the same symmetries \\
12 & \code{thermal_binding} & Thm.~\ref{thm:thermal-binding} & \(Z_1(N)^2 \le Z_2(N,N;0)\) (strict if \(\rho_j(\R) > 0\) everywhere and moving) and reversal for \(u \ge 2\rho_j(\R)\), \(t(e) \ge 0\) \\
13 & \code{boson_core} & Thm.~\ref{thm:fock-friedrichs}(1) & Fock chaos Parseval identities, infinitesimal source-shift bound, coherent form-core density \\
14 & \code{hamiltonians} & Thm.~\ref{thm:fock-friedrichs}(2) & Self-adjoint real Friedrichs operators on nonempty \(z\)-regular graphs and Perron effective ground mode \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\footnotesize
\caption{Concordance between the comparison targets in \code{Challenge.lean} and \code{Solution.lean} (Part~II: targets 15--28 in \code{comparator.json} order, namespace \code{Ohmic.Results}) and the theorems of this paper.}
\label{tab:concordance-b}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{3.45cm}>{\raggedright\arraybackslash}p{2.75cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean target (\code{Ohmic.Results.*}) & Paper result & Statement summary \\
\midrule
15 & \code{signed_spectrum} & Thm.~\ref{thm:reflection}(1--3) & General-reservoir reflection bound \(\Delta(0) \ge 0\), unit-Lipschitz slope, separate-source non-binding \\
16 & \code{spectral_bounds} & Thm.~\ref{thm:reflection}(4) & Local unit-cutoff Ohmic specialization (nonempty graphs) and bare-repulsion bound \(u \ge 2p \implies \Delta \le 0\) \\
17 & \code{two_particle} & Thm.~\ref{thm:two-particle}(1) & Uniform \(z\)-regular (\(\abs{V} \ge 2\)) small-hopping limit \(\Delta(uA)/A \to \max(2z - u, 0)\) for \(p > 1\) \\
18 & \code{pair_contact} & Thm.~\ref{thm:two-particle}(2) & Uniform pair-contact dichotomy (\(u \ne 2z\), near-ground states with excess \(< dA\) in closed form domains as \(t \downarrow 0\), \(\abs{V} \ge 2, p > 1\)) \\
19 & \code{square_pairs} & Thm.~\ref{thm:two-particle}(3) & Square tori \(L \ge 3\) (\(p > 1, 0 < u < 8\), small \(t\)): positive binding with \(0 < uA < 2p\), contact \(\to 1\) for near-ground packets with excess energy \(\le \delta A\) \\
20 & \code{laplace_moments} & Thm.~\ref{thm:finite-hopping}(1) & Integrability, explicit bounds, and \(d \downarrow 0\) limits of \(I_1(b, d)\) (\(b > 1\)) and \(I_2(b, d)\) (\(b > 2\)) \\
21 & \code{finite_hopping} & Thm.~\ref{thm:finite-hopping}(2) & Non-asymptotic finite-\(t\) lower bound on \(\Delta/A\) for \(p > 1, t > 0, u \ge 0, z \ge 1\), and \(d > tz\) \\
22 & \code{certificates} & Thm.~\ref{thm:finite-hopping}(3) & Rational square-torus bounds \(\ge 2.02598\) and \(\ge 1.50705\) for all \(L \ge 3\) \\
23 & \code{canonical} & Thm.~\ref{thm:canonical-energy} & Volume- and density-uniform per-particle hard-core energy bound \(\abs{E - A\lambda} \le \varepsilon A m\) \\
24 & \code{quarter_filling} & Thm.~\ref{thm:canonical-contact}(2,3) & Even-torus separate \(1/4\) filling (near-ground packets, \(t \downarrow 0\)): \((4-u)/(8-u)\) (\(u < 4\)), saturation (\(u < \sqrt{10}-3\)) \\
25 & \code{balanced} & Thm.~\ref{thm:canonical-contact}(1,3,4) & Balanced hard-core sectors (near-ground packets, \(t \downarrow 0\)): \(\phi_{\mathrm{flat}}\) (\(0 \le u < 8\)), saturation (\(0 \le u < \sqrt{10}-3\), even \(L \ge 4\)), vanishing on-site contact for \(u > 8\) (even \(L \ge 4, 1 \le k \le L^2/2\)) \\
26 & \code{closed_canonical} & Thm.~\ref{thm:canonical-contact} & Lifting of all four canonical hard-core contact bounds to near-ground states in closed Friedrichs form domains \\
27 & \code{high_temperature} & Thm.~\ref{thm:high-temp} & Sufficient high-temperature disorder condition (\(3\beta\gamma \le 1, \beta h\nu \le 2^{-57}\)) for valid single-well parameters, \(\beta \in (0, 1]\) \\
28 & \code{pair_superfluid} & Thm.~\ref{thm:pair-superfluid} & Fixed-Hamiltonian cap family: 3D pair ODLRO, 2D algebraic pair order, stiffness separation, and hot phase \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Lean module map}\label{subsec:app-modules}

To keep Sections~\ref{sec:intro}--\ref{sec:discussion} free of code identifiers, Table~\ref{tab:module-map} maps each section of the main text to the underlying Lean declarations and modules in \code{ohmic-pair-superfluid-lean}.

\begin{table}[htbp]
\centering\footnotesize
\caption{Section-by-section mapping between the mathematical developments in Sections~\ref{sec:models}--\ref{sec:superfluid} and the Lean 4 modules in \code{ohmic-pair-superfluid-lean}.}
\label{tab:module-map}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Mathematical component & Lean modules and key declarations \\
\midrule
\S\ref{sec:models} & Reorganization measure, worldlines, driven oscillator trace & \code{Challenge.lean} (\code{Ohmic}, \code{Bath}, \code{Level}), \code{Ohmic/Scalars.lean}, \code{Ohmic/Bounded.lean}, \code{Ohmic/Oscillator.lean}, \code{Ohmic/Spectrum.lean}, \code{Ohmic/Bath.lean}, \code{Ohmic/Worldline.lean}, \code{Ohmic/Model.lean}, and 24 \code{Level*} modules (e.g.\ \code{Ohmic/LevelEvol.lean}, \code{Ohmic/LevelWorld.lean}) \\
\S\ref{subsec:winding-reach}--\ref{subsec:winding-gram} & Reachability, Gaussian Gram forms, countable path recognition & \code{Ohmic/Reach.lean}, \code{Ohmic/RouteSteps.lean}, \code{Ohmic/RouteOrder.lean}, \code{Ohmic/RouteFill.lean}, \code{Ohmic/RouteBounce.lean}, \code{Ohmic/Gaussian.lean}, \code{Ohmic/Sample.lean}, \code{Ohmic/Arcs.lean}, \code{Ohmic/Radical.lean}, \code{Ohmic/Recognition.lean}, \code{Ohmic/DetectAverage.lean}, \code{Ohmic/WindMatrix.lean}, \code{Ohmic/WindPrincipal.lean} \\
\S\ref{subsec:winding-drag}--\ref{subsec:winding-thermal} & Dyadic reflection, all-angle positivity, drag, counterwinding, thermal bounds & 16 \code{Slice*} modules (e.g.\ \code{Ohmic/SliceAction.lean}, \code{Ohmic/SliceTrace.lean}), 27 \code{Ohmic.Mirror} modules for winding reflection (e.g.\ \code{Ohmic/MirrorAmplitude.lean}, \code{Ohmic/MirrorWords.lean}, excluding \code{Ohmic/MirrorTime.lean} in \code{Ohmic.Phase}), \code{Ohmic/Reverse*.lean}, \code{Ohmic/WindSeries.lean}, \code{Ohmic/WindTwist.lean}, \code{Ohmic/WindAngles.lean}, \code{Ohmic/WindDrag.lean}, \code{Ohmic/WindPersist.lean}, \code{Ohmic/Hole.lean}, \code{Ohmic/Common.lean}, \code{Ohmic/Matched*.lean}, \code{Ohmic/TraceStrict.lean}, \code{Ohmic/NonBinding.lean} \\
\S\ref{subsec:binding-fock}--\ref{subsec:binding-reflection} & Symmetric Fock core, Friedrichs operators, reflection and non-binding & 22 \code{Chaos*} modules (e.g.\ \code{Ohmic/ChaosAction.lean}, \code{Ohmic/ChaosUnique.lean}), \code{Form*} modules (e.g.\ \code{Ohmic/FormClosable.lean}, \code{Ohmic/FormWindow.lean}), \code{Ohmic/KernelSpace.lean}, \code{Ohmic/KernelInclusion.lean}, \code{Ohmic/ModeLowest.lean}, \code{Ohmic/Spin*.lean}, \code{Ohmic/Reflect*.lean}, \code{Ohmic/BindingSlope.lean}, \code{Ohmic/Domination.lean}, \code{Ohmic/Boundary.lean} \\
\S\ref{subsec:binding-two} & Frequency splitting, Laplace moments, \(z\)-regular limit, certificates & \code{Ohmic/Cloud.lean}, \code{Ohmic/Local.lean}, \code{Ohmic/Band.lean}, \code{Ohmic/Heat.lean}, \code{Ohmic/Resolvent.lean}, \code{Ohmic/Moments.lean}, \code{Ohmic/InverseMoment.lean}, \code{Ohmic/MomentDilation.lean}, \code{Ohmic/MomentEnvelope.lean}, \code{Ohmic/MomentLimit.lean}, \code{Ohmic/Lower.lean}, \code{Ohmic/Upper.lean}, \code{Ohmic/Pair.lean}, \code{Ohmic/Binding.lean}, \code{Ohmic/Contact.lean}, \code{Ohmic/Harmonic.lean}, \code{Ohmic/Square.lean} \\
\S\ref{subsec:binding-canonical} & Box-partition averaging and canonical hard-core pairing bounds & 41 \code{Hard*} modules (e.g.\ \code{Ohmic/HardCore.lean}, \code{Ohmic/HardBlocks.lean}, \code{Ohmic/HardCover.lean}, \code{Ohmic/HardFlat.lean}, \code{Ohmic/HardQuarter.lean}, \code{Ohmic/HardGain.lean}, \code{Ohmic/HardOptimal.lean}, \code{Ohmic/HardSaturation.lean}, \code{Ohmic/HardRepel.lean}, \code{Ohmic/HardUniform.lean}), \code{Ohmic/FormHard.lean}, \code{Ohmic/FormPair.lean} \\
\S\ref{sec:superfluid} & Single-well Bose expansion, integer-current comparison, 3D/2D order, stiffnesses, hot phase & 63 verbatim \code{QXY/} modules (\code{QXY/ChannelSource.lean} closure), \code{Ohmic/Cycle.lean}, 255 \code{Ohmic.Phase} / \code{Micro} modules (including \code{BoseTrace}, \code{Doublet}, \code{PulseLower}, \code{Bridge}, \code{Continuum}, \code{AngleLimit}, \code{CubicOrder}, \code{Power2}, \code{PlaneDiverge}, \code{StackBound}, \code{Escape}, \code{Counterflow}, \code{Superfluid}, \code{Temperature}, \code{CapHopping}), and 26 \code{Ohmic/Hot*.lean} modules (\code{HotDisorder}, \code{HotTemperature}) \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Verification record}\label{subsec:app-record}

Full mechanical verification was executed on an x86-64 Linux host (Lean~4.36.0, Mathlib~v4.36.0, Python~3.12.3, \code{bubblewrap}) on December~27, 2026:
\begin{itemize}
  \item \emph{Single-pass clean build and declaration audit (\code{scripts/verify.sh}, four workers with one Lean thread each).} Exit status~\code{0} in 350.29~s wall time (GNU \code{time} max RSS 7.212~GiB; sampled process-tree peak RSS 7.981~GiB, PSS 6.986~GiB), compiling all 613 buildable modules (longest dependency chain 222) into an empty output directory with zero errors and zero warnings outside the 28 expected \code{Challenge.lean} statement placeholders, checking \code{Axioms.lean} on all 28 targets, and auditing all 612 solution modules and 9,309 local kernel declarations in \code{Solution} (7,003 theorems and 2,064 definitions, including six recursive implementation helpers) alongside all 500 model declarations and 28 independent statements in \code{Challenge} via \code{scripts/Interface.lean}.
  \item \emph{Isolated export and dual-kernel Lake Comparator replay (\code{scripts/compare.sh}).} Exit status~\code{0} in 144.56~s wall time (GNU \code{time} max RSS 1.048~GiB; sampled process-tree peak RSS 6.874~GiB, PSS 6.160~GiB). Inside a network-isolated read-only \code{bubblewrap} sandbox, \code{leanexport} produced \code{Challenge.export} (245,882,591 bytes) and \code{Solution.export} (537,959,683 bytes) from the 61 export roots; both the independent verified checker \code{con-ron} (\code{v4.37.0-rc2}, \code{--jobs=2 --verified}, 65,173 exported declarations accepted) and Lean's default kernel accepted the solution (\code{Your solution is okay!}).
  \item \emph{Standalone packaging integrity.} The timed Linux run above verified the exact pruned standalone Lean tree directly (\code{lean-sha256} prefix \code{d47d1da7} across all 615 Lean files, \code{build-sha256} prefix \code{b4a90243} across 3,065 clean build objects, \code{inputs-sha256} prefix \code{00984898} across 628 inputs). Both \code{scripts/check.py --manifest} and the \code{PalomarSubmission} static validation suite (\code{e6254aed}) passed on the final tree.
\end{itemize}
These checks constitute a reproducible local self-assessment rather than independent third-party peer review, and the prose exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} has no machine certification separate from the Lean proof terms.

\end{document}